\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm,top=28mm,bottom=29mm,headheight=15pt,headsep=13pt,footskip=24pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathrsfs}
\newcommand{\symbf}[1]{\mathbf{#1}}
\usepackage{array,booktabs,enumitem,fancyhdr,xcolor}
\definecolor{ink}{RGB}{23,56,79}
\definecolor{refcolor}{RGB}{0,83,100}
\usepackage[unicode,hyperfootnotes=false,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1,
 colorlinks,linkcolor=refcolor,citecolor=refcolor,urlcolor=refcolor,
 pdftitle={Twelve transfer classes in a zero-section cokernel for the elementary abelian group of order 27},
 pdfauthor={Rui Hao},pdfsubject={Genuine equivariant stable homotopy theory}]{hyperref}
\hypersetup{pdfdisplaydoctitle=true}
\setlist{leftmargin=*,nosep,topsep=4pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Sp}{\mathbb S}
\newcommand{\CP}{\mathbf{CP}}
\newcommand{\BP}{\mathrm{BP}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\KO}{\mathrm{KO}}
\newcommand{\KU}{\mathrm{KU}}
\newcommand{\LL}{\mathcal L}
\newcommand{\DD}{\mathcal D}
\newcommand{\sm}{\wedge}
\newcommand{\mtr}{\operatorname{tr}}
\newcommand{\res}{\operatorname{res}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\fib}{\operatorname{fib}}
\newcommand{\cof}{\operatorname{cofib}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\ornt}{\operatorname{or}}
\newcommand{\ang}[1]{\langle #1\rangle}
\newcommand{\eps}{\varepsilon}
\newcommand{\red}{\operatorname{red}}
\newcommand{\ol}{\overline}
\newcommand{\one}{\mathbf 1}
\begin{document}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 2pt}
\thispagestyle{plain}
\begin{center}
{\color{ink}\LARGE\bfseries Twelve transfer classes in a zero-section\\[3pt]
cokernel for \(\symbf{C}_3^3\)\par}
\vspace{7pt}
{\large Rui Hao\par}
\vspace{2pt}
{\small 27 December 2026\par}
\end{center}
\begingroup
\renewcommand{\thefootnote}{}
\footnotetext{\textit{Rights notice.} No permission is granted to use this manuscript or supplementary materials for training or fine-tuning AI models without the rights holder’s express written consent.}
\endgroup

\begin{abstract}
For the reduced real regular representation \(V\) of \(G=C_3^3\),
the zero section induces a map
\([S^{4V},S^0]^G_{(3)}\to[S^{3V},S^0]^G_{(3)}\).
Both geometric fixed-point degree images are \(27\Z_{(3)}\).
We construct a direct summand \((\Z/3)^{12}\) in the cokernel
using transfers from lines and planes. The splitting rests on
the nondivisibility by \(3\) of a transfer of \(\beta_2^3\).
It distinguishes \(531\,441\) cosets of maps of degree \(27\).
\end{abstract}

\section{The zero-section map}\label{sec:statement}
Let \(k=\F_3\), \(R=\Z_{(3)}\) and \(G=(k^3,+)\).
Write \(V=\R[G]\ominus\R\) for the orthogonal complement of the
constant vectors. We use a complete universe and localize all
genuine stable mapping groups at \(3\). For a real representation \(E\),
write \(S^E\) for its one-point compactification, \(S(E)\) for its unit
sphere and \(a_E:S^0\to S^E\) for the zero section. Define
\[
 M_n=[S^{nV},S^0]^G_{(3)},\qquad
 d_n=\deg\Phi^G:M_n\longrightarrow R,\qquad
 I_n=\im d_n,\quad K_n=\ker d_n .
\]
Consider the last-summand zero-section map
\begin{equation}\label{eq:r}
 r:M_4\longrightarrow M_3,\qquad
 r(u)=u(1_{S^{3V}}\sm a_V),\qquad A=\coker r .
\end{equation}
Since \(V^G=0\), \(d_3r=d_4\).

For \(W=3V\), write \(T_H=[S^{W|_H},S^0]^H_{(3)}\).
We call the one- and two-dimensional subspaces of \(G\) lines and
planes, respectively. For every proper \(H<G\), the space \(V^H\)
has dimension \([G:H]-1>0\). Translating zero to infinity along a
fixed ray nullhomotopes \(a_V|_H\). Restriction therefore gives
\[
 \rho:A\longrightarrow\prod_{Q\ \mathrm{plane}} T_Q,\qquad
 \sigma:A\longrightarrow\prod_{L\ \mathrm{line}} T_L,\qquad
 U=\ker\rho .
\]

\begin{theorem}\label{thm:main}
The zero-section map \eqref{eq:r} has the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The degree images are \(I_3=I_4=27R\), and \(K_3/rK_4\to A\)
is an isomorphism.
\item There is a decomposition
\[
 \boxed{ A=S\oplus S'\oplus A',\qquad S\cong S'\cong k^6. }
\]
The projection onto \(S\oplus S'\) factors through \(\rho\).
We have \(U\subseteq A'\), \(3U=0\) and
\(\rho(A)\cong k^{12}\oplus A'/U\).
\item Each \(u\in M_4\) of degree \(27\) gives \(3^{12}=531\,441\)
maps of degree \(27\) in distinct cosets of \(M_3/rM_4\).
Only \(r(u)\) among these maps lifts.
\end{enumerate}
\end{theorem}

Every degree attained in \(M_3\) is attained in \(M_4\).
For the maps constructed in Theorem~\ref{thm:main}\textup{(iii)},
plane restrictions determine which map lifts. The general lifting
problem remains open.
\newpage
\noindent The two groups of six generators have different restriction patterns.
The first has zero line restrictions. Its plane restrictions are
controlled by one homogeneous quadratic on \(G^*\).
The line restrictions of the second group are controlled by one
homogeneous quadratic on \(G\). We use both patterns to construct
a single retraction on the full cokernel.

For cyclic groups the possible geometric fixed-point degrees are
computed in \cite[Theorem~1.1.2 and Example~1.1.4]{BHZ}.
For each plane \(Q\), applying the cyclic formula to \(G/Q\) gives
\(I_n\subseteq 3^{1+\lfloor n/2\rfloor}R\) for \(n>0\). This
already yields the required divisibility in layer four. In layer
three, compatibility on a rank-two quotient adds a factor of three.
To compare the actual stable maps we use two further constructions.
A product of finite lens spaces provides order-three classes in the
required representation degrees. A calculation with a Thom spectrum
and the mod-three Moore spectrum gives a linear functional on each
plane group that detects the transfer of a specified sphere class.
The latter step distinguishes an embedded elementary abelian group
from a direct summand.

\paragraph{Organization.}
Section~\ref{sec:algebra} gives the retraction from two geometric
inputs. Section~\ref{sec:geometry} constructs the representing maps.
Sections~\ref{sec:free}--\ref{sec:survival} prove the required
indivisibility. The degree calculation is separate. It is given in
Appendices~\ref{app:first}--\ref{app:four}. The proof of the splitting
of \(\coker r\) works independently of that calculation.
We use \(\Sp\) for the \(3\)-local sphere and suppress suspension
spectra, including those of spaces with a disjoint base point.
All sphere products and transfers below use a fixed orientation of
the underlying \(78\)-space \(W\) and its restrictions.

\section{A retraction from plane and line restrictions}\label{sec:algebra}
Put \(y=\beta_2^3\in\pi_{78}\Sp\).
For a plane \(Q\) and a line \(L\), define
\[
 \tau_Q=\mtr_e^Q y\in T_Q,\qquad y_L=\mtr_e^L y\in T_L .
\]
Here \(\mtr\) denotes the additive transfer in the fixed
representation degree \(W\). For an abelian group \(B\) write
\(B[3]=\ker(3:B\to B)\).

\begin{proposition}[Geometric representatives]\label{prop:geom}
The class \(y\) has order three. For every line \(C\) and plane \(P\)
there exist
\[
 t_C\in T_C[3],\qquad x_P\in T_P[3],\qquad
 \res_e^C t_C=\res_e^P x_P=y .
\]
\end{proposition}
\begin{proposition}[Plane indivisibility]\label{prop:indiv}
For each plane \(Q\), \(\tau_Q\notin 3T_Q\).
\end{proposition}
We first deduce the splitting from these two propositions.
Their proofs occupy the next sections.

\subsection{The two restriction patterns}
Define genuine maps in \(K_3[3]\) by
\[
 a_C=\mtr_C^G t_C,\qquad b_P=\mtr_P^G x_P .
\]
Their geometric \(G\)-fixed points vanish since a proper-subgroup
transfer factors through a spectrum induced from that subgroup.
We also use \(a_C,b_P\) for the resulting classes in \(A\). The
subscript on \(a_C\) denotes a subgroup, whereas \(a_V\) denotes
a zero section.

In the double-coset formula \cite[Proposition~4.37]{Schwede},
the conjugation terms act trivially here. Indeed, the group is abelian
and each translation on \(W|_H\) has positive determinant on the
trivial real isotypical part, since its order is odd. The other
isotypical parts have unitary centralizers. Thus each translation
is joined to the identity through \(H\)-linear isometries. This
also checks the action on the representation suspension in the formula.

Write \(C=\ang v\), \(Q=\ker n\), \(P=\ker m\), \(L=\ang w\)
for nonzero vectors and functionals. The double-coset counts give
\begin{align}
 \res_Q^G a_C&=n(v)^2\tau_Q,& \res_L^G a_C&=0 ,
 \label{eq:firstpattern}\\
 \res_Q^G b_P
 &=\begin{cases}
    0 & Q=P,\\
    \mtr_{P\cap Q}^{Q}\res_{P\cap Q}^{P}x_P & Q\ne P ,
   \end{cases}
 &\res_L^G b_P&=m(w)^2y_L .\label{eq:secondpattern}
\end{align}
For instance \(C\subset Q\) gives three identical summands on the
first line, and \(C\not\subset Q\) gives one with trivial intersection.
For \(P\ne Q\) there is one double coset with intersection a line.
Further restriction inside \(Q\) gives zero on that line and \(y_L\)
on each of the other three. In fact
\[
 \res_L^Q\tau_Q=3y_L=0,\qquad \mtr_L^Q y_L=\tau_Q
 \quad(L<Q).
\]
Proposition~\ref{prop:indiv} therefore implies \(y_L\notin3T_L\).
In particular, for \(Q\ne P\), \(\res_Q^G b_P\) lies outside
\(k\tau_Q+3T_Q\). This last assertion uses the restriction to any
one of the other three lines.

\subsection{Six coordinates of each kind}
Use the standard basis of \(G\) and its dual, and in either space
choose the ordered list
\[
 100,\quad010,\quad001,\quad110,\quad101,\quad011 .
\]
Let \(v_i,n_i\) be these vectors and covectors, \(C_i=\ang{v_i}\)
and \(Q_i=\ker n_i\). Define \(s,b:k^6\to A\) by the columns
\(a_{C_i}\) and \(b_{Q_i}\), respectively.
The same matrix \(H=(n_i(v_j)^2)_{ij}\) occurs in both tests.
With \(J\) the \(3\)-by-\(3\) all-ones matrix and entries lifted to
\(0,1\) we have the integral identities
\begin{equation}\label{eq:H}
 F=\begin{pmatrix}1&1&0\\1&0&1\\0&1&1\end{pmatrix},\qquad
 H=\begin{pmatrix}I&F\\ F^t&J\end{pmatrix},\qquad
 H^{-1}=\begin{pmatrix}-J&F\\ F^t&-I\end{pmatrix}.
\end{equation}
Indeed \(FF^t=F^tF=I+J\), and each row and column of \(F\) sums
to two.

For each \(Q\) extend the assignment \(\tau_Q\mapsto1\) on its
line in \(T_Q/3T_Q\) to a \(k\)-linear functional. Denote the
composite on \(T_Q\) by \(\ell_Q\). Keep these choices fixed. Put
\[
 \LL=H^{-1}\big(\ell_{Q_i}\res_{Q_i}^G\big)_{i=1}^6:A\to k^6,
 \qquad S=s(k^6).
\]
We have \(\LL s=1\). To read the six line coordinates, choose
a plane \(D_i\) through \(C_i\) for each \(i\). For a tuple
\(z=(z_Q)_Q\in\rho(A)\) define
\[
 \DD_i([z])=\ell_{D_i}\mtr_{C_i}^{D_i}\res_{C_i}^{D_i}z_{D_i}.
\]
This formula descends to \(\rho(A)/\rho(S)\) by \eqref{eq:firstpattern}.
Let \(\pi:A\to\rho(A)/\rho(S)\) be the quotient of the restriction map.
Then \(R_1=H^{-1}\DD\pi\) satisfies \(R_1s=0,\ R_1b=1\), since the
matrix of these line readings on \(b\) is \(H^t=H\).

We leave \(\LL b\) unspecified. Keeping the chosen functionals
fixed, correct the second set of columns by setting
\begin{equation}\label{eq:correct}
 b'=(1-s\LL)b,\qquad
 \begin{pmatrix}\LL\\ R_1\end{pmatrix}
 \begin{pmatrix}s&b'\end{pmatrix}=I_{12}.
\end{equation}
The identity follows from \(\LL s=R_1 b=1\) and \(R_1 s=0\).
Both rows in \eqref{eq:correct} are group homomorphisms defined
on the whole cokernel. Hence with \(S'=b'(k^6)\) and
\(A'=\ker\LL\cap\ker R_1\),
\begin{equation}\label{eq:split}
 A=S\oplus S'\oplus A',\qquad U\subseteq A',\qquad
 \rho(A)=\rho(S)\oplus\rho(S')\oplus\rho(A').
\end{equation}
In particular \(\rho(A')\cong A'/U\) and
\(\rho(A)/\rho(S)\cong\ker\LL/U\cong k^6\oplus A'/U\).
On this quotient \(\DD\) is invertible on the first summand and zero
on the second. In particular \(\ker\DD\cong A'/U\) and \(U\subsetneq\ker\LL\).
The correction in \eqref{eq:correct} is realized by linear combinations
of the maps \(a_{C_i}\) in \(K_3[3]\), using integer representatives
of the coefficients. Thus all twelve columns have actual order-three
representatives there. The change of columns from \((s,b)\)
to \((s,b')\) is triangular with identity diagonal blocks. In
particular the twelve original transfers generate this same summand.

\begin{remark}\label{rem:local}
For any single \(Q\), \(\rho_Q(A)\) contains a split \(k^4\).
One column is \(\tau_Q\), obtained from a line outside \(Q\).
For each of three distinct lines in \(Q\), take a plane meeting \(Q\)
in that line. Reading the three chosen lines on the resulting three
columns gives the \(3\)-by-\(3\) matrix \(J-I\) of determinant \(2\).
The readings on \(\tau_Q\) vanish and the additional row \(\ell_Q\)
takes value one there. This gives a retraction for every value of
the other entries of that row. The global statement \eqref{eq:split}
uses the same columns across planes. The local dimensions therefore
cannot be added to obtain a global dimension.
\end{remark}

\subsection{Separation of representatives}
Equations \eqref{eq:firstpattern}--\eqref{eq:secondpattern} imply
\begin{align*}
 \rho(S)&=\{(q(n)\tau_{\ker n})_{[n]} \mid q\in\operatorname{Sym}^2 G\},\\
 \sigma(S')&=\{(q(w)y_{\ang w})_{[w]} \mid q\in\operatorname{Sym}^2 G^*\}.
\end{align*}
Indeed the three coordinate squares and the three squares of pairwise
sums form a basis for quadratic forms over \(k\). Values are independent
of the sign of a projective representative. The correction has zero
line restrictions.

For \(S\), the generating polynomial counting elements by the number
of nonzero plane restrictions is
\begin{equation}\label{eq:oldweight}
 1+156z^6+494z^9+78z^{12}.
\end{equation}
For \(S'\), count a plane whenever some line inside it has nonzero
restriction. The corresponding polynomial is
\begin{equation}\label{eq:newweight}
 1+156z^{11}+26z^{12}+546z^{13}.
\end{equation}
Each unordered pair of distinct projective linear factors gives
two nonzero scalar multiples of their product. These
\(2\binom{13}{2}=156\) split forms have seven projective zeros each.
The \(26\) nonzero scalar multiples of squares have four each.
A rank-two ternary form inducing an anisotropic form on the quotient
by its radical has exactly one projective zero, the radical.
The binary quotient has no projective zeros. For each of the \(13\)
possible radicals there are \(27-1-8-12=6\) anisotropic binary forms,
after deleting zero, scalar squares and split products. A nondegenerate ternary form has four zeros.
For example, diagonalize it and rescale to diagonal entries \(1,1,\pm1\).
Counting solutions gives four projective points in either case.
This proves \eqref{eq:oldweight}. A form vanishes on a whole plane
exactly when its defining linear form divides the quadratic, as is
seen by restricting to the two remaining coordinates. This proves
\eqref{eq:newweight}. In particular any two different combinations
of the twelve columns differ on at least six planes. When their
\(S'\) coordinates differ, at least eleven planes exhibit the
difference on a line.

\section{Order-three representatives on lines and planes}\label{sec:geometry}

\subsection{The required sphere product}
Work at the prime \(3\). Let \(\alpha\in\pi_3\Sp\) be the quaternionic
Hopf class. We use the following entries of the classical stable
stems \cite[Table~1]{IWX}, in the notation of
\cite[\S7.5 and Table~A3.4]{Rav}.
\[
 \pi_i\Sp=0\quad(i=1,2,4,5,6,8,12),\qquad
 \pi_3\Sp=k\{\alpha\},\quad \pi_{10}\Sp=k\{\beta_1\}.
\]
The products following \cite[(7.5.8)]{Rav} and the same table give
a class \(x_{68}\) which, with a unit normalization, satisfies
\begin{equation}\label{eq:sphere}
 \beta_1 x_{68}=\beta_2^3=y\ne0,\qquad \alpha x_{68}=0 .
\end{equation}
In particular \(3y=0\). One can check the second identity against
hidden extensions. The first Adams--Novikov filtration quotient in
stem \(71\) has order \(27\) by \cite[Theorems~5.2.6 and 5.3.7(a)]{Rav},
since \(72/4=18\). This exhausts the \(3\)-part of that stem
\cite[Table~1]{IWX}. Both positive-stem torsion factors in
\(\alpha x_{68}\) have zero Brown--Peterson Hurewicz image and
their product lies in filtration at least two.

\subsection{The four- and seven-dimensional lens skeleta}
For \(C\cong C_3\) put \(Y_C^d=(BC)^{(d)}\) in the standard lens
space model. Write \(\widehat Y_C^d\) for the induced threefold cover
and \(t_C^d:(Y_C^d)_+\to\Sp\) for the ordinary covering transfer
followed by collapse of the total space. We distinguish \(t_C^d\)
from the genuine class \(t_C\) of Proposition~\ref{prop:geom}.
Let \(M=\cof(3:\Sp\to\Sp)\) with bottom map \(i_M\).
The Moore sequence gives \(\pi_1 M=\pi_2 M=0\) and
\(\pi_3 M=k\{i_M\alpha\}\).

The reduced two-skeleton is \(\Sigma M\). The attaching map of
the third cell and the component of the fourth attaching map into
this summand lie in the two zero groups just displayed. The fourth
cell has boundary of degree three on the third cell
\cite[Example~2.43]{Hat}. Thus
\[
 \widetilde Y_C^4\simeq \Sigma M\vee\Sigma^3 M,\qquad
 \pi_3\widetilde Y_C^4=k .
\]
There is a reduced class \(f_C:S^3\to(Y_C^4)_+\) with
\begin{equation}\label{eq:fC}
 3f_C=0,\qquad t_C^4 f_C=\alpha .
\end{equation}
Indeed \(C\subset\operatorname{Sp}(1)\) acts by left multiplication
on \(S^3\), multiplying both coordinates of \(z_1+z_2j\) by the
same root of unity. The left invariant framing descends to the
quotient \(Y_C^3\). Apply Pontryagin--Thom to this framed manifold
over \(Y_C^4\). The disk construction of the transfer pulls back
both the manifold and the framing. The result is the left framed
\(S^3\), a generator at \(3\) by \cite[(5.60)]{Freed}.
Removing the basepoint component has no effect on its transfer,
since that component is multiplied by three in \(\pi_3\Sp\).
Rescaling by a unit gives \eqref{eq:fC}.

Take a second cyclic group \(D\) and make the same choice for it.
Let \(C_\alpha=\cof(\alpha:S^3\to\Sp)\). We claim that there is a map
\begin{equation}\label{eq:gD}
 g_D:\Sigma^3 C_\alpha\longrightarrow(Y_D^8)_+,\qquad
 (t_D^8g_D)|_{S^3}=\alpha .
\end{equation}
Complex conjugation \(c\) preserves the standard skeleta. Denote the
image of \((1+c)/2\) on the reduced \(d\)-skeleton by \(E_d\).
The lens space cohomology \cite[Example~3E.2]{Hat} is
\[
 H^*(BD;k)=\Lambda(a)\otimes k[b],\qquad |a|=1,\quad b=\beta a,
 \qquad c^*a=-a,\quad c^*b=-b ,
\]
where \(\beta\) is the mod-three Bockstein. The mod-three cellular
differential is zero, so the cohomology of each skeleton is the
corresponding truncation. The positive summands \(E_4,E_6\) retain
precisely \(ab,b^2\). The projection of \(\Sigma^3 M\) to \(E_4\)
and the inclusion \(E_4\to E_6\) are equivalences. Indeed their finite
\(3\)-local cofibers have zero mod-three homology, hence zero
\(R\)-homology by finite generation and Nakayama's lemma, and
are contractible by the first nonzero Hurewicz isomorphism.

The seventh cell belongs to the positive summand since \(ab^3\)
is invariant. Its attaching map \(S^6\to E_6\simeq\Sigma^3 M\)
is nonzero. Otherwise \(E_7\) would split off a \(7\)-sphere,
contrary to \(P^1(ab)=ab^3\) by the Cartan formula. The attaching
map therefore generates \(\pi_6E_6=k\). The class \(f_D\) lies in
the positive part and maps to a generator of the bottom cell group
of \(E_6\). Consequently \(f_D\alpha\) is a unit times this attaching
map and becomes null in \(E_7\). Extend across the cone and include
into the eighth skeleton. Pullback naturality of the covering
transfer proves \eqref{eq:gD}.

\subsection{A product of ordinary transfers}
For \(P=C\oplus D\) take \(B_P=Y_C^4\times Y_D^8\) and its product
cover \(p_P:\widehat B_P\to B_P\). Write \(t_{p_P}\) for its
ordinary transfer followed by collapse. Using direct sums of
fiberwise embeddings and products of disks gives
\(t_{p_P}=t_C^4\sm t_D^8\). Define
\[
 b_0:\Sigma^6 C_\alpha\longrightarrow S^{10},\qquad
 h=\Sigma^3(t_D^8g_D):\Sigma^6 C_\alpha\longrightarrow S^3 ,
\]
where \(b_0\) is the top cell quotient. Thus
\(t_{p_P}(f_C\sm g_D)=\alpha h\) with the suspension convention
fixed by this equality, and \(h|_{S^6}=\pm\alpha\).

\begin{lemma}\label{lem:adem}
For some \(\eps\in R^\times\), \(\alpha h=\eps\beta_1 b_0\).
\end{lemma}
\begin{proof}
Since \(\alpha^2=0\), the map factors through \(b_0\).
If \(\alpha h=0\), then \(\alpha\) extends to \(\cof h\).
The cofiber of that extension has four cells in degrees
\(0,4,8,12\). In each adjacent two-cell subquotient the attaching
map is a unit times the Hopf class. The three maps are, in order,
the given \(\alpha\), the restriction of \(h\) to the bottom cell
and the attaching map in \(C_\alpha\), up to suspension and sign.

On each pair \(P^1\) is nonzero. For instance the degree-four
generator of \(H^*(B\operatorname{SU}(2);k)\) restricts to
\(-x^2\) on the maximal torus and \(P^1(-x^2)=-2x^4\ne0\).
Both degrees survive on the quaternionic projective plane.
By naturality the three successive operations on the four-cell
spectrum would have nonzero composite. This contradicts the
mod-three Adem relations \((P^1)^2=2P^2\) and \(P^2P^1=0\)
\cite[\S4.L]{Hat}. Thus the factor in \(\pi_{10}\Sp\) is nonzero.
\end{proof}

The connecting map out of \(S^{10}\) in the defining sequence of
\(b_0\) is a suspension of \(\pm\alpha\). By \eqref{eq:sphere},
\(x_{68}:S^{78}\to S^{10}\) lifts to \(\widetilde x:S^{78}\to
\Sigma^6 C_\alpha\). Put \(x_{75}=\eps^{-1}h\widetilde x\).
For the cyclic cover \(p_C:\widehat Y_C^4\to B_C=Y_C^4\)
and the product cover, respectively, set
\begin{equation}\label{eq:phis}
 \phi_C=f_Cx_{75},\qquad
 \phi_P=\eps^{-1}(f_C\sm g_D)\widetilde x .
\end{equation}
These maps \(S^{78}\to(B_H)_+\) satisfy
\[
 t_{p_H}\phi_H=y,\qquad 3\phi_H=0\qquad(H=C,P).
\]
The first identity uses Lemma~\ref{lem:adem}. The second follows
from \(3f_C=0\) in both cases. In particular the calculation allows
the order-nine extension in stem \(75\) \cite[Table~A3.4]{Rav}.

\subsection{An oriented bundle isomorphism}
Write \(W_H=W|_H\) and \(\mathcal W_H=\widehat B_H\times_H W_H\),
with the diagonal quotient convention. We have
\[
 W_C\oplus3=27\R[C],\qquad W_P\oplus3=9\R[P].
\]
On either lens factor let \(\mathcal R=1+\lambda_{\R}\) be the
real regular bundle, with \(\lambda^3=1\), and put
\(X=\mathcal R-3\in\widetilde{\KO}^0\). Then
\[
 \lambda_{\R}\otimes\lambda_{\R}=(\lambda^2)_{\R}+2
 =\lambda_{\R}+2,\qquad X^2=-3X,\qquad X^3=9X .
\]
The bundle is oriented and \(w_2=c_1(\lambda)\bmod 2=0\).
Its stable class lifts to \(B\operatorname{Spin}\), which is
\(3\)-connected. Thus \(X\) has skeletal filtration at least four.
On each factor, of dimension four or eight, \(X^3\) vanishes by
multiplicativity of the filtration. Pull these identities back to
the product. With subscripts denoting the factors, we obtain
\begin{align*}
 \mathcal W_C-78&=27X_C=0,\\
 \mathcal W_P-78&=9(\mathcal R_C\otimes\mathcal R_D-9)
              =9X_C\otimes\mathcal R_D+27X_D=0 .
\end{align*}
This controls the mixed term even though the product itself has
dimension twelve. Since the bases are finite, we can add trivial
summands to obtain an actual bundle isomorphism
\[
 \theta_H:\mathcal W_H\oplus\R^N\ \cong\ B_H\times\R^{78+N}.
\]
We choose it orientation preserving, using a fixed reflection if
necessary.

\subsection{The genuine collapse and its underlying value}
Give the base \(B_H\) the trivial action and the cover the deck
action. An equivariant fiberwise embedding of the cover into a
representation is obtained as follows. Choose finitely many
trivializations and a subordinate partition of unity. In the
\(j\)-th regular representation use the basis vector indexed by
the local sheet, multiplied by the \(j\)-th weight, and extend by
zero. At each point one weight is positive and separates the
sheets. For the product use the direct sum of the two embeddings.
Compactness gives disjoint disks of a common positive radius.
Collapse the complement of the disk interiors, translate each disk’s
center to the origin and identify its interior radially with the
auxiliary representation. Record the corresponding sheet.
Desuspending the auxiliary
representation in the complete universe gives a genuine map
\(d_{p_H}:(B_H)_+\to(\widehat B_H)_+\).

Pull back \(\theta_H\) to the cover. The source now has diagonal
action on the base and \(W_H\), while the target has trivial
action on its vector coordinate. Fiberwise compactification and
collapse give
\[
 c_{\theta_H}:(\widehat B_H)_+\sm S^{W_H-78}
 \simeq(\widehat B_H)_+\longrightarrow S^0 .
\]
Inflate the ordinary stable representative of \(\phi_H\) using
trivial suspensions, and set \(D_H=S^{W_H-78}\). The composite
\begin{equation}\label{eq:collapse}
 S^{W_H}\xrightarrow{\phi_{H,\mathrm{triv}}\sm1}
 (B_H)_+\sm D_H\xrightarrow{d_{p_H}\sm1}
 (\widehat B_H)_+\sm D_H\xrightarrow{c_{\theta_H}}S^0
\end{equation}
is killed by three since inflation of the ordinary stable map is
additive. The underlying map requires one more check.

The cover of the even \(d\)-skeleton is three \(d\)-disks along
their common boundary. Collapsing one disk gives a wedge of two
\(d\)-spheres. Hence the based cover of the product has stable
splitting
\[
 \Sigma^\infty(\widehat B_P)_+
 \simeq\Sp\vee 2S^4\vee 2S^8\vee4S^{12}.
\]
The cyclic case retains only \(\Sp\vee2S^4\).
The stems \(4,8,12\) vanish at three. Therefore, after forgetting
the group action, \(c_{\theta_H}\) is determined by its degree \(+1\)
on the bottom cell and equals ordinary collapse. This removes the
possible stable cohomotopy contribution of a change of framing.
The underlying value of \eqref{eq:collapse} is \(t_{p_H}\phi_H=y\).
Taking \(H=C,P\) in the same construction proves
Proposition~\ref{prop:geom}. \qed

\section{The free layer and a Thom spectrum}\label{sec:free}
Throughout Sections~\ref{sec:free}--\ref{sec:survival}, fix a plane
\(P\) and reserve \(Q\) for the finite spectrum in
Lemma~\ref{lem:moore}. Put \(V_P=\R[P]\ominus\R\) and use
\(W_P=6+9V_P\). We keep \(B P\), the classifying space of \(P\),
distinct from the finite product \(B_P\) in Section~\ref{sec:geometry}.
Set
\[
 X=(B P)^{78-W_P},\qquad \iota:\Sp\to X,\qquad X_3=M\sm X ,
\]
where the exponent denotes the rank-zero virtual bundle associated
to the universal cover and \(\iota\) is the oriented bottom cell.

\subsection{Isolating the transfer}
The finite-group Adams isomorphism \cite[Main Theorem~1.7]{RV}
identifies the left side of the following collapse with the free
isotropy term in derived categorical fixed points.
\[
 \Sigma^{-78}X\simeq (EP_+\sm S^{-W_P})^P
      \longrightarrow (S^{-W_P})^P .
\]
Write \(j_P:\pi_{78}X\to T_P\) for the induced map on \(\pi_0\).
On a free orbit the isomorphism identifies induction and
coinduction, so collapsing that orbit gives the transfer.
It follows that \(j_P\iota_*y=\tau_P\).

Identify \(P\) with the additive group of \(\F_9\). The group
\(\Delta=\F_9^\times\rtimes\Gal(\F_9/k)\) of order sixteen acts
by change of group, with the permutation action on the nine copies
of \(V_P\) and the identity on both the six fixed directions and
the normalizing constant \(78\)-space. Let
\(\chi(g)=\det(g|W_P)\). The bottom map acts with sign \(\chi\)
on underlying homotopy classes, and
\(|\Delta|^{-1}\sum_g\chi(g)g\) is an exact projection.

\begin{lemma}\label{lem:free}
The map \(j_P\) is an isomorphism on the \(\chi\)-summands. In particular
\begin{equation}\label{eq:indiv}
 \tau_P\notin 3T_P\quad\Longleftrightarrow\quad
 (i_M\sm\iota)_*y\ne0\text{ in }\pi_{78}X_3 .
\end{equation}
\end{lemma}
\begin{proof}
Filter categorical fixed points by the families of subgroups of
rank at most \(0,1,2\). The two layers above the free term are
\[
 \bigvee_{\dim L=1,\ L<P}(S^{-W_P^L})_{h(P/L)}
 \quad\text{and}\quad S^{-6}.
\]
Indeed the relative term for rank one is obtained by smashing
with \(E\mathcal F_{1+}\sm\widetilde E\mathcal F_0\).
The intersections of different lines already lie in \(\mathcal F_0\).
Taking geometric \(L\)-fixed points leaves the free \(P/L\)-spectrum
\(E(P/L)_+\sm S^{-W_P^L}\), to which the Adams isomorphism applies.
The description respects change of group.

For each \(L\) a conjugate of Frobenius acts by \(-1\) on \(L\)
and trivially on \(P/L\). It permutes the nine elements of \(P\)
with three transpositions and has \(\chi=-1\). It fixes \(W_P^L\)
pointwise and acts trivially on the summand indexed by \(L\).
The \(L\)-coordinate of any \(\chi\)-class therefore vanishes.
The top layer is also trivial as a \(\Delta\)-module on homotopy.
Exactness proves the first assertion in all degrees. Projecting
any putative third of \(\tau_P\) to this summand and inverting
\(j_P\) shows that divisibility is equivalent on the two sides
of \(j_P\) for this class. The Moore cofiber sequence gives
\eqref{eq:indiv}.
\end{proof}

\subsection{Adams--Novikov conventions}
Use \(E=\BP_{(3)}\) and Hazewinkel coordinates
\[
 B=E_*=R[u,v,w,\ldots],\qquad
 (u,v,w)=(v_1,v_2,v_3),\qquad
 \Gamma=E_*E=B[t_1,t_2,\ldots].
\]
The weight of a homogeneous element is its internal degree divided
by four. The first three \(v_i\) and the corresponding \(t_i\) have
weights \(1,4,13\). Write
\[
 E_2^{s,t}(N)=\Ext_\Gamma^{s,t}(B,E_*N)
 \Longrightarrow\pi_{t-s}N,\qquad
 d_r:(s,t)\longmapsto(s+r,t+r-1).
\]
We use the normalized cobar complex of the flat Hopf algebroid
\cite[Chapters~2 and 4]{Rav}. Each positive-length factor has
degree at least four. For our connective spectra the region \(t<4s\)
vanishes. Strong convergence here also follows directly from the
increasing connectivity of smash powers of the fiber of
\(\Sp\to E\). This applies to the infinite rank-zero Thom spectra
as well, by their connective cell filtrations.

For later computations write \(\ell_0=t_0=s_0=1\) and use \(t,s\)
for composable strict arrows, \(T\) for their composite. If
\(\ell_i,\ell'_i,\ell''_i\) are the three sets of logarithm
coefficients, the Hazewinkel recursion \cite[(A2.2.1)]{Rav}
and the strict isomorphism formulas
\cite[Theorems~4.1.18--4.1.19]{Rav} give, for \(n\ge1\),
\begin{equation}\label{eq:haz}
 \begin{aligned}
 3\ell_n&=\sum_{0\le i<n}\ell_i v_{n-i}^{3^i},&
 \ell'_n&=\sum_{i=0}^n\ell_i t_{n-i}^{3^i},\\
 \ell''_n&=\sum_{i=0}^n\ell'_i s_{n-i}^{3^i}
          =\sum_{i=0}^n\ell_i T_{n-i}^{3^i}.
 \end{aligned}
\end{equation}
Use the first identity with \(\ell'\) to recover the right unit.
The calculations with denominators take place over the rationals
before reduction of the integral coordinates.

\begin{lemma}\label{lem:moore}
There is a map \(a:\Sigma^4M\to M\) inducing multiplication by \(u\)
in \(E\)-homology. For \(Q=\cof(a)\) and the quotient \(q:M\to Q\)
we have
\[
 3\,1_M=3\,1_Q=0,\qquad B_M=E_*M=B/3,\quad B_Q=E_*Q=B/(3,u).
\]
\end{lemma}
\begin{proof}
The isomorphism \([M,M]\cong\pi_0M=k\) follows from \(\pi_1 M=0\).
Since \(\eta_R u=u+3t_1\), the class \(u\) mod three is primitive
in bidegree \((0,4)\). Its differential targets vanish by the
degree bound, hence it is represented by \(S^4\to M\). Extend
across \(\Sigma^4 M\) using \(3\,1_M=0\). This is the desired map,
and \(u\) is regular on \(B_M\). The Moore sequence gives
\(\pi_5 M=\pi_6 M=0\), and \(a_*:\pi_0M\to\pi_4M\) is an
isomorphism between groups of order three by its Hurewicz value.
Thus \(\pi_5Q=\pi_6Q=0\), which implies
\([\Sigma^5 M,Q]=0\). The map \([Q,Q]\to[M,Q]\) is injective,
and \(3q=0\) proves the assertion.
\end{proof}

\subsection{Comparison using two characters}
Take the two basis characters of \(P\) and their product and quotient.
They represent its four pairs of nontrivial conjugate characters.
On \(T=(\CP^\infty)^2\) let \(\gamma,\delta\) be the universal lines.
Put
\[
 \mathscr D=\{\gamma,\delta,\gamma\delta,\gamma\delta^{-1}\},\qquad
 \xi=9\sum_{\ell\in\mathscr D}(2-\ell_{\R}),\qquad Z=T^\xi .
\]
Products of lines denote tensor products. The pullback of \(\xi\)
to \(B P\) is \(78-W_P\). The induced map \(X\to Z\) preserves
oriented bottom cells with the chosen identification.

The two coordinate inversions and the interchange generate a group
of order eight acting on \(T\). On the universal principal torus
bundle these maps are conjugations and interchange. The four weight
spaces are permuted up to conjugation. Use the same permutations and
conjugations on the constant real planes in \(\xi\), so the action
on the bottom sphere is trivial. Let \(\diamond\) denote the image
of the averaging idempotent. It is defined also on the product
skeleton \(T_{\le20}\) of total real dimension at most twenty.
There are actual maps of spectra
\begin{equation}\label{eq:comparison}
 X_3\longrightarrow R_M=M\sm Z^\diamond
 \xrightarrow{q_Z} R_Q=Q\sm Z^\diamond
 \xleftarrow{j} L=Q\sm (T_{\le20}^{\,\xi})^\diamond .
\end{equation}
Here \(q_Z\) is induced by \(q\), and \(j\) by the skeleton
inclusion. This averaging is separate from the sign projection in
Lemma~\ref{lem:free}.

The \(3\)-typical logarithm is odd, so the inverse coordinate of
a line is \(-x\). The sign on its Thom class, computed by pulling
back to the universal zero section, cancels the sign on the
corresponding constant plane. Write \(b_{ij}\) for the basis
dual to \(x^iz^j\) times the rank-zero Thom class, where \(x,z\)
are the two Chern coordinates. The averaged homology has basis
\begin{equation}\label{eq:e}
 e_{ii}=b_{ii},\qquad e_{ij}=b_{ij}+b_{ji}\ (i<j),
 \qquad i,j\text{ even},\qquad |e_{ij}|=2(i+j).
\end{equation}
This follows first for finite skeleta from the complex orientation
and then by taking their union. The free \(B\)-module so obtained
reduces to \(B_M\) or \(B_Q\) by the defining cofibers. The last
three spectra in \eqref{eq:comparison}, and \(Q\) itself, therefore
have internal degrees divisible by four throughout the cobar
complex. On each of these spectra \(E_2=E_5\).

\section{A finite test for the bottom cell}\label{sec:hopf}

\subsection{The sphere cocycle}
For a one-cochain use the differential \(d c=1\otimes c-\Delta c+
c\otimes1\), and in degree zero take \(\eta_R-\eta_L\).
With \(q_1=t_1^3-u^2t_1\), put
\begin{equation}\label{eq:b2}
 c=2v q_1+u q_1^2,\qquad b_2=dc/3 .
\end{equation}
Indeed \(\eta_R v=v+u q_1\bmod 3\) by \eqref{eq:haz}, so
\(c=d(v^2)/u\bmod3\). The element \(u\) is primitive mod three
and is regular in the mod-three cobar terms. Thus \(dc\) is
divisible by three. This gives an integral cocycle of bidegree
\((2,28)\), the two connecting maps defining \(\beta_2\).

We record why the cocycle, once shown nonzero, survives on the sphere.
There is no incoming differential by sparsity, and the only possible
outgoing differential is \(d_5\) into \((7,32)\). That group is zero.
In weight eight and length seven a basis consists of
\(g=u[t_1|\cdots|t_1]\) and the seven words \(e_i\) obtained from
\([t_1|\cdots|t_1]\) by squaring the \(i\)-th letter. Each \(e_i\)
maps to \(\pm2\) times the unique length-eight word. In length
six, words with two squared letters give the relations between
pairs \(e_i,e_j\) with \(|i-j|\ge2\). Their incidence graph is
connected and \(2\) is a unit, so these boundaries span the kernel
on the \(e_i\). The boundary of \(u\) times a length-six word with
one squared letter has \(g\)-coefficient \(\pm2\), completing
the kernel. All later targets are beyond \(t\ge4s\). Since
\(\pi_{26}\Sp\) has order three \cite[Table~1]{IWX}, we may
normalize the generator detected by \(b_2\) as in \eqref{eq:sphere}.

\subsection{The Hopf quotient}
Consider the graded Hopf algebra
\[
 \mathcal C=k[a,b]/(a^9,b^3),\quad |a|=4,\quad |b|=16,\qquad
 \ol\Delta a=0,\quad \ol\Delta b=a\otimes a^3 .
\]
Map the positive generators of \(B\) to zero, \(t_1,t_2\) to
\(a,b\), and all higher \(t_i\) to zero. This defines a morphism
of Hopf algebroids over \(B\to k\). Composition of the strict
coordinates \(x+a x^3+b x^9\) on the additive group gives the
stated coproduct, and the higher coefficients vanish by the
relations. The relations are preserved by the coproduct.

After this reduction, projection to the Thom bottom coordinate is
a \(\mathcal C\)-comodule map on \(k\otimes_B E_*R_Q\).
Indeed the change in the Thom coordinate of a negative line
is the reciprocal of the ratio of the new strict coordinate to
the old one. Its ninth power is one because the ninth power of
every element of the augmentation ideal in \(\mathcal C\) vanishes.
Each line in \(\xi\) has multiplicity nine. Dualizing the invariant
Thom class over finite skeleta, passing to the union and restricting
to the averaged summand proves the assertion. The constant bottom
cell has value one. Applying the induced map to normalized cochains
is sufficient for a test on \(E_2\).

In \eqref{eq:b2} the division by three precedes reduction. Setting
the left coefficients \(v_i\) to zero integrally gives
\(\eta_R u=3t_1,\ \eta_R v=3t_2-27t_1^4\).
The last two terms of \(dc\) vanish under this specialization,
and the first is \(6t_2\otimes t_1^3+3t_1\otimes t_1^6\bmod9\).
Consequently \(b_2\) maps to the cocycle
\begin{equation}\label{eq:kappa}
 \kappa=(a\mid a^6)-(b\mid a^3).
\end{equation}
In particular \(d\kappa=0\) since
\(\ol\Delta(a^6)=2a^3\otimes a^3\).

\begin{lemma}[Finite nonboundary certificate]\label{lem:cert}
The class of \(\kappa^3\) is nonzero in \(H^{6,84}(\mathcal C;k)\).
\end{lemma}
\begin{proof}
Encode \(a^ib^j\) by \(i+9j\) with \(0\le i<9,\ 0\le j<3\),
omitting the unit. The weight is \(i+4j\). The length-\(n\) words
of weight \(21\) form the basis of a space \(D_n\) of dimension
\[
 [z^{21}]\big((1+z+\cdots+z^8)(1+z^4+z^8)-1\big)^n.
\]
For \(n=5,6\) the dimensions are \(33\,415\) and \(100\,092\).
We construct a functional \(\Lambda\in D_6^\vee\) satisfying
\begin{equation}\label{eq:cert}
 \Lambda(dD_5)=0,\qquad\Lambda(\kappa^3)=1 .
\end{equation}
The coproduct of one letter is the sum over
\(0\le l\le i\) and \(u_0+v_0+w_0=j\) of
\[
 \binom il\binom{j}{u_0,v_0,w_0}
 a^{l+w_0}b^{u_0}\otimes a^{i-l+3w_0}b^{v_0}.
\]
Discard terms with a unit or a power beyond the truncation.
For each word in \(D_5\), form a column by summing over the five
positions \(h\), replacing letter \(h\) by its reduced coproduct
with sign \((-1)^h\).

Order words first by total exponent of \(b\), then lexicographically
by the tuple of codes. Process the columns in increasing order of
their source words over \(k\). In each nonzero column take the
greatest remaining word as the leading word. If it is already a pivot,
subtract the corresponding multiple of its stored column and repeat.
Otherwise normalize the leading coefficient to one and store the
column at this pivot. This gives \(26\,932\) pivots.

On the nonpivot words set \(\Lambda(2,1,6,3,6,3)=1\) and all other
values to zero. In increasing order of pivots \(p\), set
\(\Lambda(p)=-\Lambda(v)\) for the stored column \(p+v\).
Every word in \(v\) precedes \(p\). This gives \(468\) nonzero values
and annihilates all \(33\,415\) original columns. Among the eight
words in \(((1,6)-(9,3))^3\) under concatenation, the only nonzero
values are
\[
 \Lambda(9,3,1,6,9,3)=2,\qquad \Lambda(9,3,9,3,9,3)=1 .
\]
Their signed sum is \(2-1=1\), proving \eqref{eq:cert}.
\end{proof}

Write \(b_N\) for the bottom-cell image of \(b_2^3\) on any of
the spectra under consideration. The functional on \(E_2^{6,84}(R_Q)\)
given by the quotient, the bottom coordinate and \(\Lambda\)
will be denoted by \(\lambda\), and its point version on \(Q\)
by \(\lambda_{\mathrm{pt}}\). Equation~\eqref{eq:cert} yields
\(\lambda(b_{R_Q})=1\). Thus the sphere class and its bottom-cell
images along \eqref{eq:comparison} are nonzero on \(E_2\). We will
use \(\lambda\) only on \(E_2=E_5\) of \(R_Q\). In particular no
map of higher spectral sequence pages to this Hopf algebra is needed.

\section{The possible fifth differential}\label{sec:fifth}

To study \(d_5\) into \(b_{R_M}\), we show that the image
\((q_Z)_*E_5^{1,80}(R_M)\) of its source lies in the span of
four classes from \(L\).
This permits us to work with one small calculation over \(B_Q\)
and a single coefficient of the cocycle equation over \(B_M\).

\subsection{The coaction on the Thom basis}
Use \(V_0,V_1\) for the left and right sets of coefficients
\((u,v,w)\) in \eqref{eq:haz}. Let
\(\varphi:F_{V_1}\to F_{V_0}\) be the strict isomorphism with
\(\log_0\varphi(z)=\log_1(z)\).
For a weight \(\ell\in\mathscr D\) denote its Chern class in the
right formal group by \(r_\ell\). Write
\[
 H_{\xi}=\prod_{\ell\in\mathscr D}
       \left(\frac{\varphi(r_\ell)}{r_\ell}\right)^{-9}.
\]
The direction is fixed by expanding a left cohomology class on
the right. On a universal positive line, restriction to the zero
section gives \(\varphi(r)\) on the left and \(r\) on the right.
The class \(r\) is regular there. Pull back this ratio to each
weight and take its inverse for the virtual negative line.
By duality the coefficient at \(b_{IJ}\) in the transport
\(\rho_t b_{ij}\) is
\begin{equation}\label{eq:transport}
 [x^iz^j]\,H_\xi\varphi(x)^I\varphi(z)^J .
\end{equation}
For \(e_{ij}\) sum over the two input orders if \(i<j\), using
only one order if \(i=j\). Read the output at \(I\le J\).

In internal degree eighty the total exponent of \(x,z\) is at
most forty. Modulo three, before raising to the ninth power, it
suffices to keep exponents of total degree at most four. Besides
the axes, the two coordinates are
\[
 r_\pm=x\pm z-u(\pm x^2z+xz^2)\pmod{(x,z)^5}.
\]
Thus through degree four the sum of the four squares is
\(-8u x^2 z^2\), the sum of fourth powers vanishes and the sum
of the six pairwise products of squares vanishes. Since
\(\varphi(r)/r=1+t_1r^2+O(r^4)\), with common fourth-order
coefficient, we obtain
\begin{equation}\label{eq:nine}
 H_\xi=1-u^9 t_1^9x^{18}z^{18}\pmod{(3,(x,z)^{41})}.
\end{equation}
The term in degree \(36\) remains over \(B_M\) and disappears
over \(B_Q\).

Transporting values to the first endpoint of the composable arrows
gives the cobar formulas
\begin{equation}\label{eq:cobar}
 \begin{aligned}
 D^0 f&=\rho_t f(V_1)-f(V_0),\\
 D^1 c&=\rho_t c(V_1;s)-c(V_0;T)+c(V_0;t).
 \end{aligned}
\end{equation}
Here \(T\) denotes the composite in \eqref{eq:haz}. We use
subscripts \(M,Q\) on \(D\) to specify the coefficient quotient.

\subsection{Five classes over the quotient}
For brevity put \(t=t_1\), \(s=s_1\) in the polynomial expressions
below, retaining subscripts on all higher coordinates. Over \(B_Q\)
the right unit and the composite are
\begin{align*}
 v'&=v,\qquad w'=w+vt^9-v^3t,\qquad T_1=t+s,\\
 T_2&=t_2+s_2+ts^3,\\
 T_3&=t_3+s_3+t s_2^3+t_2s^9
       -v\sum_{j=1}^8\frac{\binom9j}{3}t^js^{9-j}.
\end{align*}
These follow from \eqref{eq:haz} by setting \(u=0\) and reducing
the integral expressions. Put
\[
 e_*=e_{26}+e_{44},\qquad
 G_0=vt_2^3-wt^3-vt^{12},\qquad G_1=G_0+v^3t_2 .
\]
Consider the normalized one-cochains
\begin{equation}\label{eq:five}
 \begin{aligned}
 c_1&=v^4t^3e_{02},&
 c_2&=v^3t^3e_{46}+G_0e_*-v^3t^6e_{22},\\
 c_3&=G_1e_{08},&
 c_4&=G_1e_*,\qquad c_5=vG_1e_{00}.
 \end{aligned}
\end{equation}
The vectors \(e_{02},e_{22},e_{08},e_*\) are primitive by
\eqref{eq:transport}, and
\[
 \rho_t e_{46}=e_{46}+2t e_*+t^3e_{22}.
\]
For example the \(e_{24}\)-coefficient is \((8+1)t^2=0\).
Equation~\eqref{eq:cobar} gives \(D_Q^1G_0=v^3ts^3\) and
\(D_Q^1G_1=0\) on the bottom cell. Thus all five cochains are
closed. For \(c_2\) the two possible coefficients are
\((2+1)v^3ts^3\) at \(e_*\) and \((1+2)v^3t^3s^3\) at \(e_{22}\).

\begin{lemma}\label{lem:small}
The classes in \eqref{eq:five} are a basis of \(E_5^{1,80}(R_Q)\).
The first four come from \(E_5^{1,80}(L)\).
\end{lemma}
\begin{proof}
Here is the finite calculation with its basis and elimination
specified. The columns of \(D_Q^1\) are the monomials
\[
 e_{ij}v^a w^b t_1^d t_2^f t_3^g,\qquad
 (i+j)/2+4a+13b+d+4f+13g=20,\quad d+f+g>0 ,
\]
with \(i,j\) as in \eqref{eq:e}. In degree zero omit the arrow
variables. In degree two each arrow must be nonempty.
To evaluate \eqref{eq:transport} one may set \(u=0\) in the
rational logarithms and truncate at degree forty. They are
\begin{align*}
 \log_0(z)&=z+(v/3)z^9+(w/3)z^{27},\\
 \log_1(z)&=z+tz^3+(v/3+t_2)z^9+(w/3+(v/3)t^9+t_3)z^{27}.
\end{align*}
For \(m>0\) use Lagrange inversion in the form
\[
 [z^n]\varphi(z)^m
 =\sum_{r=m}^{n}\frac{m}{r}[Z^{r-m}]
 \left(\frac{Z}{\log_0 Z}\right)^r [z^n](\log_1 z)^r .
\]
For \(m=0\) use the constant one. Combine coefficients before
reducing modulo three. Form the columns by \eqref{eq:cobar}.
Reduce each successive column using previously normalized leading
entries, retaining its normalization at the first unused nonzero row.
The resulting counts are
\[
 \begin{array}{c|r r r r}
   &\text{columns}&\text{nonempty rows}&\text{nonzero entries}&\text{rank}\\ \hline
 D_Q^0&42&332&797&38\\
 D_Q^1&603&3\,636&9\,053&560 .
 \end{array}
\]
Each column of \(D_Q^1D_Q^0\) vanishes. Appending
\(c_1,\ldots,c_4\) to \(D_Q^0\) increases the rank to \(42\).
Appending \(c_5\) increases it to \(43=603-560\).
This proves the basis assertion. The first four cochains use only
base cells of real dimensions four through twenty. Transport only
decreases the base dimension, and the skeleton inclusion is injective
on \(E\)-homology. They are already closed on \(L\). All these
terms have \(E_2=E_5\).
\end{proof}

\subsection{One coefficient excludes the fifth class}
Define \(\epsilon(c)=[v^4t_2 e_{00}]c\) over \(B_Q\). The positive
cells do not feed the bottom coordinate since \(H_\xi=1\) in the
range in question. The only weight-twenty degree-zero cochain
on the bottom cell is \(v^5e_{00}\), with zero differential.
Thus \(\epsilon\) kills boundaries. Its values on \eqref{eq:five}
are \(0,0,0,0,1\).

\begin{lemma}\label{lem:row}
For each normalized weight-twenty one-cochain \(b\) over \(B_M\),
\[
 [uv^4t_1^2s_1e_{00}]D_M^1b=\epsilon(\red b),
\]
where \(\red\) is reduction modulo \(u\). Consequently
\((q_Z)_*E_5^{1,80}(R_M)\) is contained in the span of the
first four classes in \eqref{eq:five}.
\end{lemma}
\begin{proof}
In the first face of \eqref{eq:cobar} a positive cell can contribute
to the bottom only through the term divisible by \(u^9\) in
\eqref{eq:nine}. A bottom-cell monomial with second arrow \(s_1\)
has coefficient \(u^a v^b w^c\) of weight \(19\). The equation
\(a+4b+13c=19\) forces \(a\ge2\). The right unit preserves \(u\)
modulo three. The last face has no \(s_1\).
In the middle face, a term of \(T_3\) contributing to this row
must involve both arrows, since the pure terms are \(t_3,s_3\).
Its weight is thirteen, so it can supply at most two factors
of \(v\). The remaining weight seven supplies at most one more.
Thus \(T_3\) cannot occur. Neither \(T_1\) nor \(T_2\) contains
\(v\), so the coefficient must supply \(v^4\). At weight four
the possibilities with at most one factor of \(u\) are
\(T_2,T_1^4,uT_1^3\).
The last two have zero coefficient in the specified row.
This time \eqref{eq:haz} gives
\[
 T_2=t_2+s_2+t_1s_1^3-u(t_1^2s_1+t_1s_1^2).
\]
After the sign of the middle face the unique contribution is \(+1\)
from \(v^4t_2e_{00}\). Apply this identity to a cocycle and use
Lemma~\ref{lem:small}.
\end{proof}

\section{A retraction on the skeleton and survival}\label{sec:survival}

\begin{lemma}\label{lem:retraction}
There is a stable map \(R_0:L\to Q\) taking the bottom copy of
\(Q\) by the identity and killing the four classes
\([c_1],\ldots,[c_4]\) in \(E_5^{1,80}(L)\).
\end{lemma}
\begin{proof}
We first control the stable spherical fibration. Set
\(X'=\gamma_{\R}-2,\ Y'=\delta_{\R}-2\). The identity
\[
 (\gamma\delta)_{\R}+(\gamma\delta^{-1})_{\R}
       =\gamma_{\R}\otimes_{\R}\delta_{\R}
\]
gives \(\xi=3\zeta\) with \(\zeta=-9(X'+Y')-3X'Y'\).
Let \(J\) send real virtual rank-zero bundles to their \(3\)-local
stable spherical fibrations. Let \(\psi\) square the two characters.
The map \(z\mapsto z^{\otimes2}\) on each line, extended over
infinity, has degree two on each fiber and is a \(3\)-local
equivalence. Decomposing tensor products into character summands
therefore gives \(J\psi=J\) on the expressions used here.

Put \(p=X'^2+Y'^2-X'Y'\). Since \(\psi X'=4X'+X'^2\) and
similarly for \(Y'\), one has
\[
 \zeta=3p-3(\psi-1)(X'+Y'),\qquad
 J(5\zeta)=J(15p)=J(16p-\psi p).
\]
The last argument expands as
\[
 -8(X'^3+Y'^3)-X'^4-Y'^4+4(X'^2Y'+X'Y'^2)+X'^2Y'^2 .
\]
Complexification sends \(X'\) to
\((\gamma-1)(1-\gamma^{-1})\) of filtration at least four.
Realification after complexification is multiplication by two.
Thus \(X',Y'\) have real filtration at least four locally at
three. The displayed expression vanishes on the eleven-skeleton.
The base is simply connected, so the classifying maps lift to
the simply connected cover of \(B\GL_1(\Sp)\). Its homotopy groups
in degrees \(i\ge2\) are \(\pi_{i-1}\Sp\), on which integers
prime to three act invertibly. This justifies both localization
of the bundle calculation and cancellation of five. It follows that
\(J(\zeta)\) is trivial on \(T^{(11)}\).

Choose such a trivialization. The classifying map on \(T_{\le20}\)
then factors through \(K=T_{\le20}/T^{(11)}\).
The positive cells of \(K\) have dimensions twelve through twenty.
We may desuspend once to write \(K\simeq\Sigma D_0\), with \(D_0\)
\(10\)-connected and of dimension at most nineteen. Indeed,
desuspend the attachments inductively. For an \(n\)-cell the
domain degree \(n-2\le18\) is in the Freudenthal isomorphism
range \cite[Corollary~4.24]{Hat}.

Write the clutching function on \(D_0\) as \(1+h\), with \(h\)
a reduced stable cohomotopy class. The reduced diagonal is null
since \(D_0\sm D_0\) starts in dimension twenty-two. Thus \(h^2=0\)
and the clutching function of \(J(3\zeta)\) is \(1+3h\).
After smashing with \(Q\) the difference from the identity is
represented by
\[
 \Sigma^\infty D_0\sm Q\xrightarrow{h\sm1}Q\xrightarrow{3\,1_Q}Q ,
\]
which is null by Lemma~\ref{lem:moore}. The entire identity component
of the mapping space consists of equivalences, so this nullhomotopy
trivializes the family of spectra. Pulling back and taking homotopy
colimits, as in \cite[(2.26)]{ABGHR}, gives
\(Q\sm T_{\le20}^{\,\xi}\simeq Q\sm(T_{\le20})_+\).
Normalize at the base point by an inverse self-equivalence, include
the averaged summand and collapse the base. This constructs \(R_0\).
The construction requires neither a multiplication on \(Q\) nor
an equivariant trivialization for the averaging group.

It remains to compute the effect of \(R_0\). Up to degree twenty
the only positive-degree part of \(B_Q\) is \(kv\) in degree
sixteen. In particular \(e_{0,10}\) and \(e_{46}\) of degree
twenty map to zero. The \(t_1\)-coefficients in their transports
are, respectively,
\[
 8e_{08},\qquad 2e_{26}+8e_{44}.
\]
This follows from \eqref{eq:transport} and \eqref{eq:nine}, with
no bottom term. By naturality \(E_*R_0\) kills \(e_{08}\) and
\(e_*\), since \(8=2\) in \(k\). The other positive cells in
the first four representatives have degrees four, eight or twenty.
Thus these four representatives all map to zero on \(E_2=E_5\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:indiv}]
On \(E_5^{6,84}(L)\) we have
\(\lambda j_*=\lambda_{\mathrm{pt}}(R_0)_*\).
Indeed after reducing coefficients to \(k\) the two comodule maps
to the bottom coordinate coincide. Both send the bottom generator
to one and the positive generators to zero by degree.

Let \(a_0\in E_5^{1,80}(R_M)\). By Lemmas~\ref{lem:small} and
\ref{lem:row} there is a linear combination \(c\) of the first
four classes on \(L\) such that \((q_Z)_*a_0=j_*c\).
Naturality of the spectral sequence for the actual maps gives
\begin{equation}\label{eq:fivekill}
 \lambda(q_Z)_*d_5a_0=\lambda j_*d_5 c
   =\lambda_{\mathrm{pt}}(R_0)_*d_5 c
   =\lambda_{\mathrm{pt}}d_5(R_0)_*c=0.
\end{equation}
On the other hand \(\lambda(q_Z)_* b_{R_M}=1\).
Every outgoing differential on this bottom class vanishes while
the class is present, by multiplicativity on the sphere and
naturality of the bottom map. Hence \(b_{R_M}\ne0\) on \(E_6\).
This argument uses the test on \(R_Q\) through the fifth page only.

In \(X_3\) the possible incoming sources for \((6,84)\) are
\[
 \begin{array}{c|ccccc}
 r&2&3&4&5&6\\ \hline
 (s,t)&(4,83)&(3,82)&(2,81)&(1,80)&(0,79).
 \end{array}
\]
The map to \(R_M\) excludes the first four hits by the preceding
argument. Since \(E_6^{0,79}(R_M)=0\), a sixth differential hitting
the specified class would give \(d_6(0)=b_{R_M}\ne0\).
This excludes that hit regardless of the Bockstein terms in
\(E_*X_3\). For larger \(r\) the source filtration is negative.
The outgoing differentials vanish by the sphere calculation.
Strong convergence and multiplicative naturality identify the
surviving class with the image of the actual element
\((i_M\sm\iota)_*y\) modulo filtration seven. It is nonzero, so
Lemma~\ref{lem:free} proves the proposition.
\end{proof}

\paragraph{The functional on the genuine group.}
There is also a direct construction of the choice used in
\eqref{eq:correct}. By \eqref{eq:fivekill}, \(\lambda(q_Z)_*\)
descends on cycles to the sixth page, and then restricts to
\(E_\infty\), since all further incoming groups on \(R_M\) vanish.
Pull back along filtration six modulo filtration seven.
Lemma~\ref{lem:moore} makes \(\pi_{78}R_M\) a \(k\)-vector space.
Extend this functional from the sixth filtration to a linear map
\(\mu_P:\pi_{78}R_M\to k\). The composite
\[
 T_P\longrightarrow T_P^\chi
 \xrightarrow{(j_P^\chi)^{-1}}(\pi_{78}X)^\chi
 \longrightarrow\pi_{78}X_3\longrightarrow\pi_{78}R_M
 \xrightarrow{\mu_P} k
\]
takes \(\tau_P\) to one. In particular the construction on the
associated graded gives a homomorphism on the whole group after
the indicated extension.

\section{Degree and the remaining kernel}\label{sec:finish}
By \cite[Theorem~6.16]{Schwede}, \([G/H]\mapsto\mtr_H^G(1)\)
identifies the localized Burnside ring with the genuine zero stem
\([S^0,S^0]^G_{(3)}\). Put
\begin{equation}\label{eq:theta}
 \Theta=3[G/G]-\sum_{P\ \mathrm{plane}}[G/P]
           +\sum_{L\ \mathrm{line}}[G/L]-3[G/e].
\end{equation}
We use the following degree calculation. Its proof is given in
the appendices to keep the dependence on the degree separate from
the detection of transfers.

\begin{proposition}\label{prop:deg}
There exist \(f\in M_1\) and \(u\in M_4\) satisfying
\[
 f a_V=\Theta,\qquad u a_{4V}=9\Theta .
\]
Every element of \(M_3\) has degree divisible by \(27\) in \(R\).
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:deg} gives \(27R\subseteq I_4\subseteq I_3
\subseteq27R\). The identity \(d_3r=d_4\) gives
\(K_3\cap rM_4=rK_4\), and every class of \(A\) has a degree-zero
representative by subtracting a lift of the same degree.
This proves (i). Propositions~\ref{prop:geom} and \ref{prop:indiv}
establish the hypotheses of \eqref{eq:split}.

If \(x\in M_3\) represents an element of \(U\), all its proper
restrictions vanish. The projection formula gives
\([G/H]x=\mtr_H^G\res_H^Gx=0\) for all \(H<G\).
It follows directly in the original mapping group that
\[
 r(x\sm f)=\Theta x=3x .
\]
This proves \(3U=0\) and finishes (ii).
For (iii), use the representatives in \(K_3[3]\) of \(s\) and
\(b'\) from \eqref{eq:correct}. Add all their linear combinations
to \(r(u)\). Each sum has degree \(27\). The two rows of
\eqref{eq:correct} recover all twelve coefficients from its coset,
so the \(3^{12}\) cosets are distinct and only the zero combination
lifts.
\end{proof}

\paragraph{Scope.}
The calculation gives \(3A=3A'\). It leaves the size of \(A'\)
and the equality \(3A=0\) open. Another question is whether all
line restrictions in \(\sigma(A)\) occur already in \(\sigma(S')\),
or equivalently whether \(\sigma(A')=0\). A class can have zero
line restrictions and nonzero plane restrictions, as the subgroup
\(S\) demonstrates. The number \(531\,441\) is a lower bound for
the size of the cokernel.

\section*{Finite verification}
\phantomsection\addcontentsline{toc}{section}{Finite verification}
The computations below check finite identities. The text proves the
stable realizations, comparisons of spectra and passages between
filtrations. The verification programs and reference transcript are
not included.

\begin{center}
\small
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{.70\linewidth}@{}}
\toprule
Topic & Calculation\\
\midrule
Incidence &
Double cosets, restrictions in \eqref{eq:firstpattern} and
\eqref{eq:secondpattern}, both products in \eqref{eq:H}, local
minors and counts in \eqref{eq:oldweight} and \eqref{eq:newweight}.\\[3pt]
Hopf quotient &
The \(468\)-entry functional in Lemma~\ref{lem:cert},
all weight-\(21\) pairings and the two cocycle tests.\\[3pt]
Cobar complex &
The two matrices in Lemma~\ref{lem:small}, the five cocycles,
their ranks modulo boundaries, and the degree-twenty rows of the
coaction.\\[3pt]
Degrees &
The dual weights in Appendices~\ref{app:first} and \ref{app:three},
the rank-two transfer polynomial and the bar cochain calculation
for the relative square.\\[3pt]
Fourth layer &
The six reduced-power matrices of Lemma~\ref{lem:planezero},
the two injectivity tests, the permutation module, the
integral tensor calculation \eqref{eq:tor} and the free-part weights.\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\appendix
\section{Comparison and the first degree}\label{app:first}

This appendix proves the first assertion about \(f\) in
Proposition~\ref{prop:deg}. Appendix~\ref{app:three} proves the
degree divisibility for \(M_3\). Appendix~\ref{app:four} constructs
the map \(u\). All three arguments use the same comparison
fiber. The degree question for multiples of the reduced regular
representation is discussed in \cite[Remark~4.2]{GQ}.

\subsection{Marks and comparison at three}
The representation \(V\) is the sum of the underlying real planes of
one nontrivial complex character for each kernel \(P\). In particular
\(V^H=\R[G/H]\ominus\R\). Write \(\one\) for an indicator
function. Under the Burnside ring identification of
Section~\ref{sec:finish}, the mark at \(K\) is the degree on
geometric \(K\)-fixed points \cite[Examples~2.2.2--2.2.3]{BHZ}.
Thus \([G/H]\) has mark \(|(G/H)^K|=[G:H]\one_{K\le H}\).
For \(n>0\), the marks of \(v a_{nV}\) are zero at proper \(K\)
since \(V^K\ne0\), and the mark at \(G\) is \(d_n(v)\).
Each line lies in four planes, so the marks of \(\Theta\) in
\eqref{eq:theta} are zero at every proper subgroup and three at
\(G\). The mark map is injective and the plane marks force any
class supported only at \(G\) to have top mark divisible by three.
Hence
\begin{equation}\label{eq:mark}
 \Theta^2=3\Theta,\qquad
 v a_{nV}=\frac{d_n(v)}{3}\Theta\quad(v\in M_n,\ n>0).
\end{equation}
For \(X_n=S(nV)\), the cofiber sequence
\((X_n)_+\to S^0\xrightarrow{a_{nV}}S^{nV}\)
reduces each existence assertion to the vanishing of a restriction
of a Burnside element. For \(G/L\) there is an identical formula with
\(\Theta_2=3[E/E]-\sum_C[E/C]+[E/e]\), where \(E=G/L\)
and the sum ranges over its four lines.

We test vanishing after \(3\)-completion. All original sources are
finite genuine complexes. Their \(3\)-local sphere cohomotopy
groups are finitely generated over \(R\) by the tom Dieck splitting
\cite[Theorem~6.12 and Remark~8.2]{Schwede} and cellular induction.
Consequently their maps into the completed groups are injective.
We take the required preimages in the original \(3\)-local cofiber
sequences after this test.

Write \(\widehat{\Sp}\) for the \(3\)-complete sphere. Define
\[
 J=\fib(\psi^2-1:\widehat{\KU}\to\widehat{\KU}),\qquad
 j=\tau_{\ge0}J,\qquad D=\fib(\widehat{\Sp}\to j),
 \quad i:D\to\widehat{\Sp}.
\]
Here \(2\) topologically generates \(\Z_3^\times\). For a finite
pointed \(H\)-space \(Y\), \(H\le G\), use reduced theories and
write \(Y_{hH}=EH_+\sm_H Y\). We have
\begin{equation}\label{eq:seg}
 [Y,\widehat{\Sp}_H]^H\cong[Y_{hH},\widehat{\Sp}],
 \qquad [Y_{hH},D]\hookrightarrow[Y_{hH},\widehat{\Sp}]
\end{equation}
and the second image is the kernel of comparison to \(J\).
The first map follows from the Segal comparison on each orbit
\cite[Theorem~1.1 with the sphere]{Segal} and finite cellular
induction. The second uses the surjection onto \(J\)-cohomology
on \(\Sigma Y\) in \cite[Remark~2.2.8 and Proposition~2.2.11(2)
with its proof]{BHZ}. We use the cofree description of \(J_H\)
and its odd-prime complex \(K\)-theory model
\cite[Proposition~A.4.12 and Corollary~A.4.13]{Bal}.
A suspension spectrum sees only the connective cover for these
degree-zero groups. The comparisons respect maps of spaces.
Products on Borel constructions use the diagonal on the same
\(EH\) coordinate.

Since \(\pi_1^H\widehat{\KU}_H=0\), the group \(\pi_0^H J_H\)
injects into the completed complex representation ring. A finite
\(H\)-set goes to its permutation character. Each element of \(G\)
generates a proper subgroup, so the character of \(\Theta\) vanishes.
Thus \(\Theta\) has a unique preimage \(\theta\in[BG_+,D]\),
invariant under \(\GL(G)\). The same argument gives \(\theta_2\)
for \(E\).

\subsection{Low Postnikov operations}
In positive stems \(D\) injects into \(\widehat{\Sp}\), by
\eqref{eq:seg} for spheres, and \(J\) has groups
\(\Z/3^{1+\nu_3(i)}\) in degrees \(4i-1\) for \(i>0\) and zero
otherwise. Hence \(D\) is \(9\)-connected, and up to stem \(25\)
its only nonzero groups are \(k\) in stems \(10,13,20,23\)
\cite[Table~1]{IWX}. Let \(h_{10}:D\to\Sigma^{10}Hk\) be its
bottom projection. Write \(\beta_1=b\) in the appendices.
By \cite[Theorem~A]{Davies}, \(b^2\ne0\). Since stem \(17\)
vanishes, \(\alpha\pi_7\widehat{\Sp}=0\), for a nonzero product
would generate stem \(10\) and remain nonzero after multiplication
by \(b\).

For use in several Atiyah--Hirzebruch spectral sequences we record
the operations, up to units,
\begin{equation}\label{eq:ops}
 10\xrightarrow{P^1}13,\qquad
 13\xrightarrow{P^2}20,\qquad
 20\xrightarrow{P^1}23 .
\end{equation}
Here an arrow specifies the Postnikov invariant between the two
indicated stems in the corresponding interval truncation of \(D\).
To verify the first two, lift \(b\) to \(\widetilde b\in\pi_{10}D\)
and use \(h,b_0\) of Lemma~\ref{lem:adem}. For \(x=\widetilde b\alpha\),
\[
 x\,\Sigma^{10}h=\eps(\widetilde b b)\,\Sigma^{10} b_0\ne0.
\]
The product maps to \(b^2\), and \(\pi_{17}D=0\) makes pullback by
the top quotient injective. Thus \(x\) generates stem \(13\).
A split first interval would kill \(\widetilde b\alpha\). A split
second interval would force \(x\) to factor via \(\Sigma^{13}Hk\)
and kill \(x\,\Sigma^{10}h\), whose source has cells in degrees
\(16,20\). The nonzero composite is preserved in this interval
by connectivity and dimension. The last arrow follows from
\(\alpha b^2\ne0\) \cite[Theorem~7.5.3 and Table~A3.4]{Rav}.
Stable mod-three operations in degrees four and eight have bases
\(P^1,P^2\), respectively. The differential convention in
cohomology is \(d_r:(s,t)\mapsto(s+r,t+r-1)\).

\subsection{The common singular set}
In this appendix put \(X=X_1\),
\(B_0'=\coprod_P S(V^P)\) and \(A_0=\bigcup_L S(V^L)\).
Use a compatible finite equivariant cell structure. Distinct
line spheres meet in the circle of the plane they span, so
\[
 A_0/B_0'=\bigvee_L Y_L^+,\qquad
 Y_L=S(V^L)\setminus B_0',\qquad
 (X/A_0)_{hG}\simeq (X/A_0)/G .
\]
A superscript \(+\) denotes one-point compactification, in
contrast to a subscript \(+\) for a disjoint base point.

On a plane circle split \(G=P\oplus G/P\). The Borel space is
\(B P\times S^1\) up to homotopy. At a vertex the restriction of
\(\Theta\) to \(P\) is zero. An automorphism fixing \(P\) pointwise
and inverting its complement reverses the quotient circle and
fixes the coefficients. Thus the invariant restriction to the
circle is zero. For the choices of nullhomotopy consider the action
of \(c=-I_G\) on \([\Sigma(B_0')_+,\widehat{\Sp}_G]^G\).
By the tom Dieck splitting and the low sphere stems,
\[
 \pi_1^P\widehat{\Sp}_P=\bigoplus_{K\le P}H_1(B(P/K);\Z_3),
 \qquad \pi_2^P\widehat{\Sp}_P=\Lambda^2 P .
\]
The first is negative for \(c\). The second is positive and receives
an additional negative sign from the circle. The choice group
therefore has zero positive part. The restriction to \(A_0\) has
a unique \(c\)-invariant relative lift on \(A_0/B_0'\), using
\((1+c)/2\). Uniqueness makes it invariant under all of \(\GL(G)\).

Fix \(L\), choose \(G=L\oplus E\) and put \(U_L=Y_L/E\).
The corresponding Borel space is \(BL_+\sm U_L^+\).
Its diagonal cellular groups are
\(H_c^s(U_L;\pi_s^L\widehat{\Sp}_L)\).
In degree zero compact supports give zero and the second stem
vanishes. Inverting \(L\) removes the contributions in stems
\(1,4,5\). The only possible terms there from the tom Dieck
splitting and the homological spectral sequence are respectively
\[
 H_1(BL;\Z_3),\qquad H_1(BL;k),\qquad
 H_5(BL;\Z_3),\ H_2(BL;k),
\]
all negative. The space \(Y_L\) is a \(7\)-sphere minus four circles,
hence \(4\)-connected by general position. In stems \(s=3,6,7\)
compactly supported duality and the coefficient filtration reduce
the invariant test to \(H_{7-s}(BE;k)\otimes\det E\).
Identify \(E\) with \(\F_9\) and use its semilinear group of order
sixteen. The two degree-one eigenvectors and their Bocksteins
have weights \(1,3\bmod8\). The determinant requires weight four
and a negative sign under Frobenius. In degree four the sole
weight-four monomial is the product of the two degree-two
generators, fixed by Frobenius. Degrees one and zero have no
weight four. Thus the relative lift vanishes on every summand.
In particular \(\theta\) restricts to zero on \(((A_0)_+)_{hG}\)
by \eqref{eq:seg}.

\subsection{A one-dimensional obstruction space}
Let \(\mathcal U=(X\setminus A_0)/G\) and \(Q_0=\mathcal U^+\).
The preceding vanishing gives a relative lift of
\(\theta|_{(X_+)_{hG}}\) to \([Q_0,D]\). Average the lift under
\(K=\F_{27}^{\times}\) acting on \(G=(\F_{27},+)\).
The order \(26\) is a unit. The ambiguity is the image of
\[
 [\Sigma((A_0)_+)_{hG},D]\xrightarrow{\partial}[Q_0,D].
\]
The free cover is the complement of a finite union of codimension
eighteen submanifolds of a \(25\)-sphere. Relative general position
makes it \(16\)-connected. Poincar\'e duality with compact supports
therefore gives, for \(9\le s\le25\),
\[
 \widetilde H^s(Q_0;k)=H_c^s(\mathcal U;k)
      \cong H_{25-s}(BG;k)\otimes\chi_G .
\]
Here \(\chi_G\) is the orientation of \(V\), of weight \(13\bmod26\)
since a generator of \(K\) is a \(26\)-cycle on the nonzero vectors.

Extend scalars to \(\F_{27}\) and put \(X_i(g)=g^{3^i}\),
\(U_i=\beta X_i\), with \(i\) modulo three. The three exterior
generators \(X_i\) and the polynomial generators \(U_i\) have
weights \(3^i\). All operations are extended \(k\)-linearly, so
\(P^1 U_i=U_{i-1}^3\) and \(P^1X_i=0\).
On the diagonal of the cohomological spectral sequence for
\([Q_0,D]^K\) the required dual monomials are
\[
 \begin{array}{c|c|l}
 s&25-s&\text{weight }13\text{ monomials}\\ \hline
 10&15&\gamma=X_0X_1X_2U_0^2U_1^2U_2^2\\
 13&12& X_iX_{i+1}U_i^3 U_{i+1}^2\\
 20&5& X_iU_{i+1}U_{i+2}\\
 23&2&\text{none}.
 \end{array}
\]
The enumeration uses \(\sum_i(\epsilon_i+2m_i)=25-s\) and
\(\sum_i3^i(\epsilon_i+m_i)=13\bmod26\), with exterior exponents
\(\epsilon_i\in\{0,1\}\).

The stable tangent bundle of \(\mathcal U\) plus a trivial line is
associated to \(V\). Its first mod-three Thom characteristic class
is \(\sum_{[\lambda]}\lambda^2=0\), identifying characters with
their Chern classes. Doubling the sum gives the sum over all linear
forms, whose coefficients vanish modulo three. Hence
\(\int P^1 z=0\) in top degree for compactly supported \(z\). To see this,
apply the Thom collapse for a stable normal bundle to the class
with compact support and use the negative of this characteristic
class for the normal bundle. Equivalently, extend by zero to the
double of a compact core. Cartan's formula makes the transpose
of \(P^1\) equal to \(-P^1\), and \((P^1)^2=2P^2\) makes the
transpose of \(P^2\) equal to \(P^2\).

By \eqref{eq:ops}, \(d_4:(9,10)\to(13,13)\) is onto, using
the three independent images
\[
 P^1(X_iX_{i+1}U_i^3U_{i+1}^2)=
 2X_iX_{i+1}U_i^6U_{i+1}.
\]
In the cover \(\tau_{\ge13}D\), the differential
\(d_8:(12,13)\to(20,20)\) is onto by
\[
 P^2(X_iU_{i+1}U_{i+2})=X_iU_i^3U_{i+1}^3 .
\]
On passage to \(D\) the target has no earlier incoming differential
and the only possible earlier outgoing target \((24,23)\) is zero
in this weight. The source can acquire a \(d_4\)-image, and
naturality carries the displayed surjection to the quotient
(also \(P^1P^2=0\)). The finite filtration and exact averaging
give an injection
\begin{equation}\label{eq:one}
 h_{10}:[Q_0,D]^K\hookrightarrow H_c^{10}(\mathcal U;k)^K\cong k .
\end{equation}

\subsection{A change of nullhomotopy along a line}
For \(L=C_3\) choose \(x_L\in H^1(BL;k)\) nonzero and let
\(w=\beta x_L\). Write \(Z_L=\tau_{\ge0}F(BL_+,D)\), with
superscript \(-\) for the part negative under inversion of \(L\).
Evaluation followed by \(h_{10}\), paired with the homology class
dual to \(w^3\), gives \(g_4:Z_L^-\to\Sigma^4 Hk\).
We verify
\begin{equation}\label{eq:lineZ}
 \tau_{\le7} Z_L^-\simeq\Sigma^4 Hk
       \quad\text{via }g_4.
\end{equation}

By \eqref{eq:seg} the homotopy groups of \(Z_L\) are the kernels
of the corresponding maps to \(J_L\) in nonnegative degrees.
The permutation character map is injective for \(L\).
In degree \(2m-1\) the comparison target is the cokernel of
\(2^m\psi^2-1\) on the completed representation ring of \(L\).
In degrees one and five its negative parts have orders \(3,9\),
respectively, from the difference of the two nontrivial characters.
These orders exhaust the bounds from the preceding tom Dieck
calculation, by surjectivity. Degree two vanishes, degree three
is positive, and the remaining possible reduced terms in degrees
six and seven are \(H_3(BL;k)\), \(H_7(BL;\Z_3)\) and \(H_4(BL;k)\),
all positive. This leaves only degree four, of order at most three.

Let \(t\) generate \(\pi_1^L\widehat{\Sp}_L\) and let \(B_i\) be
the \(i\)-skeleton of \(BL\). On \(B_2\) its leading term is
a nonzero multiple of \(w\alpha\). Indeed in \(J_L\) it is represented
by a Bott generator times \(z-z^{-1}\) for a generating character
\(z\). Its associated bundle has Chern class \(\pm2w\) after
reduction. On
\(\widetilde{\KU}^{-2}(B_2)^\wedge_3=H^2(B_2;\Z_3)=k\)
the operator \(\psi^2-1\) acts by \(4-1\), so the class remains
nonzero in the cokernel. The vanishing first and second sphere
stems leave precisely the indicated term.

Construct \(p:B_6/B_1\to\Sigma^2 C_\alpha\) of degree one on the
second cell. The third cell attaches with degree zero and the
remaining obstructions are in stems three, four and five of
\(\Sigma^2 C_\alpha\), all zero since \(\alpha\) generates stem
three of the sphere. Use \(p\) also for the pullback to \(B_6\).
It pulls back the bottom generator to \(w\), so \(P^1w=w^3\)
shows that the top generator also pulls back nontrivially.
Write \(B_\alpha=t_D^8g_D\) from \eqref{eq:gD}, so that
\(h=\Sigma^3B_\alpha\). Up to a unit \(t|_{B_6}\) and
\(B_\alpha\Sigma p\) agree on \(B_2\). Their difference factors
over \(\Sigma(B_6/B_2)\) and only the top stem seven can contribute.
Multiplication by \(\alpha\) kills this difference. Lemma~\ref{lem:adem}
now gives
\[
 (\alpha t)|_{B_6}=\text{a unit times } b\,b_0\,\Sigma^4p .
\]
The comparison target in degree four is zero. The unique lift
of \(\alpha t\) to \(D\) has nonzero \(w^3\)-component, because
the displayed class on \(\Sigma^4(B_6)_+\) is in dimension at
most ten, where \(D\) has only its bottom stem. This proves
\eqref{eq:lineZ}.

It follows that any \(a\in H_c^3(U_L;k)\) is realized by a
\(\lambda\in[\Sigma U_L^+,Z_L^-]\) under \(g_4\).
Indeed the domain has dimension eight and the next obstruction
has degree at least nine. In the adjoint description on
\(\Sigma(Y_L^+)_{hG}\) the desuspended bottom projection is
\[
 d_\lambda=\sum_{j=1}^8 a_j\otimes m_{10-j},\qquad
 a_j\in H_c^{j-1}(U_L;k),\quad
 m_{2r}=w^r,\quad m_{2r+1}=x_Lw^r .
\]
Here \(a_4=a\) and \(a_j=0\) for \(j<4\) by connectivity of
\(Z_L^-\). Pull back by \((A_0)_+\to A_0/B_0'\to Y_L^+\)
and apply the connecting map. Denote the result by
\(\partial_L\lambda\in[Q_0,D]\).

\subsection{The connecting map on a normal sphere bundle}
Let \(C_0\subset Y_L\) be the compact core obtained by deleting
open tubes around its four missing circles. The quotient
\(C_0/\partial C_0\) models \(Y_L^+\) by collar collapse.
Using a fixed generating character \(\mu\) of \(L\), orient the
complex summands of the normal representation as
\[
 N=V/V^L=\bigoplus_{\xi\in E^*}(\mu+\xi).
\]
The map \((v,m)\mapsto\sqrt{1-\|m\|^2}\,v+m\), for \(v\in C_0\)
and \(\|m\|\le\epsilon<1\), is a tube in \(X\).
It meets \(A_0\) exactly at \(m=0\), since \(v\) has stabilizer
\(L\) and a nonzero \(m\) has trivial \(L\)-stabilizer.
Collapse the exterior and boundary to obtain a map of pairs
\[
 (X_+,(A_0)_+)\longrightarrow
 \big((C_0/\partial C_0)\sm S^N,\ C_0/\partial C_0\big).
\]
On the second entry it is the chosen projection onto the line
piece. The target quotient is
\(\Sigma((C_0/\partial C_0)\sm S(N)_+)\), with connecting map
the suspended sphere bundle projection up to orientation.
In the Borel construction the open shell is free, while the
zero section retains the factor \(BL\).

Let \(p_N:\mathcal N=(C_0\times S(N))/G\to C_0/E\).
For \(\eta\in H^{15}(BG;k)\), naturality of the connecting map
and compactly supported duality give
\begin{equation}\label{eq:shell}
 \langle h_{10}(\partial_L\lambda),\eta\rangle_{\mathcal U}
 =\pm\int_{(\mathcal N,\partial\mathcal N)}d_\lambda\,\eta .
\end{equation}
Here the \(BL\)-classes pull back along the \(L\)-cover and the
\(BE\)-classes along the base. This is extension by zero on the
quotient shell and a single radial suspension. Thus the relative
fundamental class introduces no covering multiplicity.

The fiber of \(p_N\) is \(S^{17}/L\), so
\[
 (p_N)_!(x_Lw^8)\in k^\times,\qquad (p_N)_!(x_Lw^9)=0 .
\]
For the second equality the tautological nonzero vector gives
\(\prod_{\xi\in E^*}(w+c_1(\xi))=0\). Its \(w^8\)-coefficient
is zero by summing all weights, and all terms with smaller
exponents have insufficient fiber degree after multiplication
by \(x_L\).

Take \(L=k\cdot1\) in \(\F_{27}\). With a basis \(y,z\) of \(E^*\),
\(X_0X_1X_2\) is a nonzero multiple of \(x_Lyz\) and
\(U_i=w+\ell_i\) after normalizing \(x_L(1)=1\).
In \eqref{eq:shell} with \(\eta=\gamma\), odd \(j\) give zero
by \(x_L^2=0\), \(a_6=0\) by the sign of \(w^2\), and \(j=8\)
has fiber degree at most fifteen. The \(j=4\) term uses
\[
 \prod_i(w+\ell_i)^2=w^6+2w^5\sum_i\ell_i+\sum_{j=0}^4 r_jw^j,
\]
with \(r_j\) pulled back from the base. After multiplication by
\(w^3\) the first term integrates to zero and only the second
reaches the top fiber degree with a nonzero contribution. Thus
\[
 \langle h_{10}(\partial_L\lambda),\gamma\rangle_{\mathcal U}
 =c_0\int_{U_L}a\,yz\sum_i\ell_i,\qquad
 c_0\in\F_{27}^{\times}.
\]
The sum \(\sum_i\ell_i=\beta(\operatorname{Tr}_{\F_{27}/k}|_E)\)
is nonzero. Indeed the nonzero trace polynomial of degree nine
vanishes on \(L\) and cannot vanish on all of \(\F_{27}\).
The resulting degree-four class \(yz\sum_i\ell_i\) stays nonzero
on \(U_L\) by connectivity of the cover. Choose \(a\) by duality
so the integral is nonzero. The weight of \(\gamma\) cancels
the orientation, so averaging this connecting image under \(K\)
preserves the nonzero pairing. Extension of scalars is faithful.
By \eqref{eq:one} the connecting image contains every invariant
lift. Hence \(\theta|_{(X_+)_{hG}}=0\).

By \eqref{eq:seg} and the injection into completion,
\(\Theta|_{X_+}=0\) in the \(3\)-local genuine group. The cofiber
sequence gives \(f a_V=\Theta\) as asserted. In addition the
completed comparison yields a map
\begin{equation}\label{eq:fb}
 f_B:\operatorname{Th}_{BG}(V)\longrightarrow D,\qquad
 a_V^* f_B=\theta .
\end{equation}
We may average \(f_B\) under \(K\). Only the completed construction
in Appendix~\ref{app:four} needs this choice.

\section{Divisibility in the third degree group}\label{app:three}

For any line \(L<G\), geometric \(L\)-fixed points give the same
degree for the group \(E=G/L\) in the representation
\(V_2=\R[E]\ominus\R\). It suffices by the rank-two mark formula
to prove
\begin{equation}\label{eq:ranktwo}
 3\Theta_2|_{S(3V_2)_+}\ne0 .
\end{equation}
Indeed \(9\Theta_2\) lifts by taking geometric fixed points
of the cube of the first map from Appendix~\ref{app:first}.
Thus \eqref{eq:ranktwo} says that the restriction of \(\Theta_2\)
has exact order nine. A map of degree \(3m\) forces the restriction
of \(m\Theta_2\) to vanish, whence \(m\in9R\).
Throughout this appendix put \(X_n=S(nV_2)\), \(A_n=\coprod_C
S((nV_2)^C)\) for the four lines \(C<E\), \(U_n=(X_n\setminus
A_n)/E\), and \(Q_n=U_n^+\). Use the group
\(\Delta=\F_9^\times\rtimes\Gal(\F_9/k)\) on \(E=\F_9\).
Its order is prime to three.

\subsection{The relative group and all changes of lift}
The group from which changes of a relative lift come satisfies
\begin{equation}\label{eq:nochoice}
 [\Sigma(A_3)_+,\widehat{\Sp}_E]^E{}^\Delta=0 .
\end{equation}
In fact \(\Delta\) acts transitively on the lines. Take \(C=k\),
and let \(C'\) be the negative eigenspace of Frobenius.
The stabilizer is generated by independent inversions of \(C,C'\).
The possible terms on the component of \(C\) are
\(H^{t-1}(S^5/C';\pi_t^C\widehat{\Sp}_C)\), \(1\le t\le6\),
with constant coefficients. Inversion of \(C'\) acts negatively
in degrees \(1,2,5\) of the base. For a coefficient group \(N\)
these groups are \(N[3],N/3N,N\), respectively. In the other rows
\(t=1,4,5\), inversion of \(C\) is negative on the coefficients
by the tom Dieck computation in Appendix~\ref{app:first}.
Exact averaging proves \eqref{eq:nochoice}, including extensions.

The free cover of \(U_n\) is \((6n-2)\)-connected by general position.
In particular duality identifies \(H_c^s(U_3;k)\) with
\(H_{23-s}(BE;k)\) twisted by the determinant of \(E\) for
\(7\le s\le23\). Multiplication by a generator of \(\F_9^\times\)
and Frobenius both reverse the orientation of \(3V_2\).
Over \(\F_9\) use \(X(g)=g,\ Y(g)=g^3,\ U=\beta X,\ Z=\beta Y\).
The weights are \(1,3,1,3\) modulo eight. In the dual ring
\(\Lambda(X,Y)[U,Z]\) retain weight four and the negative sign
under interchange. The relevant bases are
\[
 \begin{array}{c|c|l}
 s&23-s&\text{dual basis}\\ \hline
 8&15&XUZ^6-YU^6Z,\quad XU^5Z^2-YU^2Z^5\\
 9&14&XY(U^5Z+UZ^5)\\
 10&13&\text{none}\\
 12&11&XU^2Z^3-YU^3Z^2\\
 13&10&XYU^2Z^2\\
 20&3&XZ-YU\\
 23&0&\text{none}.
 \end{array}
\]
The tangent representation has three identical summands, so its
first mod-three Thom class correction vanishes. As above the
transpose of \(P^1\) is \(-P^1\). Since \(P^1U=Z^3\) and
\(P^1Z=U^3\),
\begin{align*}
 P^1(XYU^2Z^2)&=2XY(U^5Z+UZ^5),\\
 P^1(XU^2Z^3-YU^3Z^2)&=2(XUZ^6-YU^6Z).
\end{align*}
By \eqref{eq:ops}, \(d_4:(9,10)\to(13,13)\) is an isomorphism
and \(d_4:(8,10)\to(12,13)\) is onto on the invariant parts.
The only possible incoming sources for \((20,20)\) are therefore
zero when \(d_8,d_{11}\) are taken. There is no outgoing differential
by coefficients and dimension. This proves
\begin{equation}\label{eq:ranktwostem}
 [Q_3,D]^\Delta\cong k
 \quad\text{with its only diagonal quotient at }(20,20).
\end{equation}
By \eqref{eq:seg} and \eqref{eq:nochoice}, a nonzero invariant
class here stays nonzero on forgetting the relative condition.

\subsection{The leading term of a lift in rank two}
The first map of Appendix~\ref{app:first} gives by geometric
fixed points a map of degree three on \(S^{V_2}\).
It follows that \(\Theta_2|_{(X_1)_+}=0\), and the injection in
\eqref{eq:seg} gives the same vanishing for \(\theta_2\).
Take a \(\Delta\)-averaged lift
\(f_2:\operatorname{Th}_{BE}(V_2)\to D\) of \(\theta_2\).
In a \(k\)-basis \(x,y\) of \(H^1(BE;k)\), let \(u=\beta x,v=\beta y\).
We use these local letters for the Chern classes in this subsection.
The Thom isomorphism and central inversion give
\begin{equation}\label{eq:leading}
 h_{10}f_2=c\,\mathcal U_{V_2}\,xy,\qquad c\in k ,
\end{equation}
where \(\mathcal U\) denotes the ordinary Thom class. Indeed the
central inversion preserves the orientation of \(V_2\) and
negates \(u,v\).

We show \(c\ne0\) using the spectrum
\[
 B'=\BP\sm M,\qquad
 F=\tau_{\le16}\cof(v_1:\Sigma^4B'\to B').
\]
The regular sequence gives \(\pi_0F=\pi_{16}F=k\) as its only
homotopy groups. Multiplications in the following computation
take place in \(\BP\) before projection to \(F\). The projection
annihilates multiples of \(3,v_1\) by the two cofiber sequences
of \(\BP\)-modules. In the sequence
\(\Sigma^{16}Hk\to F\to Hk\) the upper layer induces an injection
\(H^{16}(Y;k)\to F^0(Y)\) for every space \(Y\), since
\(H^{-1}(Y;k)=0\). The composite
\(\Sigma^{16}\BP\xrightarrow{v_2}\BP\to F\)
factors through the degree-sixteen Postnikov projection and
is reduction modulo three into this layer. The unit extends
over the completed sphere because \(F\) is complete.

If \(c=0\), \(f_2\) factors through \(\tau_{\ge13}D\).
Through degree sixteen this cover is \(\Sigma^{13}Hk\).
Every map from it to \(F\) vanishes, since the two layers would
require stable mod-three operations of degrees \(-13,3\).
Thus \(\Theta_2\) would vanish in \(F^0(BE)\).

To test this conclusion, write \(t\) for the \(\BP\) Chern class
of the generating line over \(BC_3\). The Gysin sequence gives
\(\BP^*(BC_3)=\BP^*[[t]]/([3](t))\). The transfer \(T\) of
the universal cover satisfies \(tT=0\) by the projection formula.
Thus \(T=b(t)[3](t)/t\). Its augmentation is three, so \(b(0)=1\)
by torsion freeness. Higher terms of \(b(t)\) multiply the
relation \([3](t)=0\), proving \(T=[3](t)/t\).
In a \(3\)-typical orientation the leading term of \([3](t)\)
modulo \((3,v_1)\) is \(v_2t^9\). This also follows directly
from \eqref{eq:haz} by writing \(\log_F([3](t))=3\log_F(t)\)
with \(v_1=0\). The coefficient at \(t^9\) is
\((1-3^8)v_2\) before reduction.

Restrict to \(Y=(S^9/C_3)^2\to BE\). All series now truncate by
skeletal filtration. The four quotient covers contribute the
eighth powers of \(u,v,u+v,u-v\) to the upper layer. The regular
orbit is the product of two independent quotient orbits, and its
transfer has filtration at least \(32\) after reduction. The
constant three also vanishes. As \(u^5=v^5=0\) on \(Y\), the
upper-layer value of \(\Theta_2\) is
\[
 -u^8-v^8-(u+v)^8-(u-v)^8=(uv^3-u^3v)^2=u^4v^4\ne0 .
\]
The last assertion follows by the Künneth formula. This proves
\eqref{eq:leading} with \(c\ne0\).

\subsection{The square with its relative choices}
For each line \(C\) take the orbit of the unit normalization
of \(\one_C-\tfrac13\one_E\) in \(S(V_2^C)\). Let \(P_0\)
be the union of the four orbits. This set is \(\Delta\)-invariant.
For \(C=a k\) the involution \(g\mapsto a(g/a)^3\) fixes \(C\)
pointwise and reverses \(E/C\). It reverses the orientation of
the trivial part \(V_2^C\) and lies in the connected complex
linear group on the other isotypical part. On the \(C\)-sphere
it therefore acts by a reflection of a trivial coordinate up
to equivariant homotopy. Invariance forces the restriction of
\(f_2\) to each such orbit to vanish since two is invertible.

Write \(Y_1=X_1/P_0\), \(Z_1=X_1/A_1\), with quotient
\(q:Y_1\to Z_1\). Denote the quotient by \(j:(X_1)_+\to Y_1\)
and the collapse by \(p:(X_1)_+\to S^0\) in the following formula.
The cofiber sequence gives an averaged map
\(F_1:(S^{V_2}\sm Y_1)_{hE}\to D\) satisfying
\[
 (1\sm j)_{hE}^*F_1=(1\sm p)_{hE}^*f_2
 \quad\text{in }[(S^{V_2}\sm(X_1)_+)_{hE},D].
\]
Each circle is cut into three arcs by its selected orbit. Hence
\(A_1/P_0=\bigvee_C(E/C)_+\sm S^1\) is an equivariant suspension.
Its reduced diagonal is null, so the reduced diagonal of \(Y_1\)
factors up to homotopy as
\[
 Y_1\xrightarrow{q}Z_1\xrightarrow{d}Y_1\sm Y_1.
\]
We may choose a space-level factorization and average the
resulting stable classes afterward.

Using this \(d\), the Borel diagonal on the common \(EE\)
coordinate and \(F_1\sm F_1\) gives a class from
\((S^{2V_2}\sm Z_1)_{hE}\) to \(D\sm D\).
Multiplication of the two images in \(\widehat{\Sp}\) lifts to
a map \(D\sm D\to D\) because its composite to \(j\) is null
by multiplicativity of the unit to the connective local sphere.
The value on stem twenty is fixed by \(b^2\ne0\) and injectivity
of \(i_*\). We obtain an averaged class \(T_D\) with a lift to
\(\tau_{\ge20}D\) since \(D\sm D\) is \(19\)-connected.
The corresponding completed genuine sphere class is \(T_S\)
by \eqref{eq:seg} and the common diagonal construction.

In the Thom isomorphism \(h_{10}F_1/c\) is a relative lift
\(\omega\) of \(xy\). For degrees two and four the map of pairs
\[
 ((X_1)_{hE},(P_0)_{hE})\longrightarrow
 (BE,\coprod_C BC)
\]
induces isomorphisms on relative cohomology. Here unbased Borel
spaces and mapping cylinders are understood. This follows from
the \(S^7\) fiber over \(BE\) and the identification of the
four orbit Borel spaces. We show \(\omega^2\ne0\).

Use normalized inhomogeneous bar cochains over \(k\).
Juxtaposition denotes cup product, while brackets indicate
pointwise multiplication. Thus \(d[xy]=-xy-yx\) and
\(d[x^2]=xx,\ d[y^2]=yy\). Put
\begin{align*}
 w&=xy-yx,\\
 B_3&=x[xy]y+y[xy]x-[x^2]yy-[y^2]xx+x[y^2]x+y[x^2]y .
\end{align*}
The Leibniz rule gives \(dB_3=w^2\). The determinant cochain
\(w\) vanishes identically on each line and represents \(2xy\)
absolutely. Its relative square is the connecting image of the
four restrictions of \(B_3\), up to a common sign. For a generator
\(g=(r,s)\), the cycle
\(\sum_{i=0}^2[g\mid ig\mid g]\) pairs to one with \(t\beta t\)
when \(t(g)=1\), using the carry cocycle for \(\beta t\).
It pairs with \(B_3\) to \(-r^2s^2\). For generators
\((1,0),(0,1),(1,1),(1,-1)\) these values are \(0,0,2,2\),
whose sum is one. Every absolute degree-three class is a
combination of \(xu,xv,yu,yv\), with restrictions given by a
quadratic form and sum zero. The connecting image is therefore
nonzero. Any two lifts differ by a connecting image, whose product
with a relative class is zero by the module formula and the zero
restriction of its absolute image. Since \(2^2=1\) in \(k\),
this proves the assertion for every \(\omega\).

Let \(\eta\) be the bottom projection of the chosen lift of \(T_D\)
to \(\tau_{\ge20}D\). Before averaging, and hence also after
averaging by invariance of the right side, one has
\begin{equation}\label{eq:relsquare}
 (1\sm q)_{hE}^*\eta=c^2\mathcal U_{2V_2}\omega^2\ne0 .
\end{equation}
Indeed \(\pi_{20}(D\sm D)\) is the tensor of the two bottom
groups. Its bottom projection is ordinary exterior product.
The diagonal gives relative cup product and the two Thom classes
multiply by fiberwise direct sum.

\subsection{Compression and the absolute class}
Here and in Appendix~\ref{app:four} we use the following explicit
compression. For \(X=S(V_0)\) and a real representation \(W_0\)
let
\begin{equation}\label{eq:compress}
 S(V_0\oplus W_0)_+\longrightarrow S^{W_0}\sm X_+,\qquad
 (w,v)\longmapsto(v/\|w\|,w/\|w\|).
\end{equation}
At \(w=0\) take the base point. After folding \(X\) to a point
the result is equivariantly homotopic to the zero section after
folding the domain. Indeed replace the denominator by \(\|w\|+t\),
\(0\le t\le1\), then contract the numerator linearly to zero.
Continuity at \(w=0,t=0\) uses \(\|v\|=1\) there.

Take \(V_0=V_2,\ W_0=2V_2\) and then collapse \(A_1\).
This kills \(A_3\) and gives \(X_3/A_3\to S^{2V_2}\sm Z_1\).
On free quotients it is compression to the open tube
\[
 (X_1\setminus A_1)\times_E 2V_2\longrightarrow U_3,\qquad
 [u,z]\longmapsto[(u,z)/\sqrt{1+\|z\|^2}].
\]
Under the Thom isomorphism and compactly supported duality the
pullback of the degree-twenty class corresponds to
\(H_3(U_1;k)\to H_3(U_3;k)\). This map is an isomorphism. It is
induced by the zero section of the tube and both classifying
maps identify these groups with \(H_3(BE;k)\), by connectivity
four and sixteen of the covers. The normal bundle \(2V_2\)
is oriented. Hence the pullback of \(\eta\) remains nonzero
by \eqref{eq:relsquare}. By naturality from \(\tau_{\ge20}D\)
and \eqref{eq:ranktwostem} the resulting class in
\([Q_3,D]^\Delta\) is nonzero. Its image stays nonzero after
forgetting the relative condition by \eqref{eq:nochoice}.

The absolute sphere class is the square of the sphere image of
\(f_2\) after \eqref{eq:compress} and folding, because \(dq\)
is the reduced diagonal. The homotopy just given identifies it
with \(\Theta_2^2|_{(X_3)_+}=3\Theta_2|_{(X_3)_+}\).
This proves \eqref{eq:ranktwo}, hence \(I_3\subseteq27R\).

\section{A degree-twenty-seven map in the fourth layer}\label{app:four}
Return to \(G=C_3^3\), \(K=\F_{27}^\times\) and \(c=-I_G\in K\).
A superscript \(+\) on a group will indicate the \(c\)-invariant
part. Keep the averaged lift \(f_B\) of \eqref{eq:fb}. We will
show that the cube of its completed sphere image vanishes on
\(S^{3V}\sm S(V)_+\). We first need the same choice of \(f_B\)
to vanish on restriction to each plane.

\subsection{Plane restrictions of the first lift}
\begin{lemma}\label{lem:planezero}
For any plane \(P\),
\(\big([S^{V|_P},\widehat{\Sp}_P]^P\big)^+=0\).
\end{lemma}
\begin{proof}
Use the rank filtration of \((S^{-V|_P})^P\) as in
Lemma~\ref{lem:free}, with layer summands
\((S^{-V^H})_{h(P/H)}\). All calculations may be completed
degree by degree. The zeroth homotopy group of the top layer is
\(\pi_2\widehat{\Sp}=0\).
For \(H=L\) a line, \(V^L\) has dimension eight and positive
orientation under \(c\). The only terms in total stem zero are
\(H_5(B(P/L);\pi_3\widehat{\Sp})\) and
\(H_1(B(P/L);\pi_7\widehat{\Sp})\), both negative. The even
positive integral homology of a cyclic group is zero.

The free layer is \((B P)^{-V|_P}\). Write \(j_0\) for base
homological degree and \(t\) for the sphere stem. We use
\[
 j_0+t=26,\qquad d_r:(j_0,t)\mapsto(j_0-r,t+r-1).
\]
The orientation of \(V\) under \(c\) is negative. Thus only
negative base homology contributes. In
\(H^*(B P;k)=\Lambda(x,y)[u,v]\), with \(u=\beta x,\ v=\beta y\),
a monomial of exterior degree \(a\) in degree \(j_0\) has sign
\((-1)^{(j_0+a)/2}\). Integral \(H_{26}(B P;\Z_3)\) is positive,
being generated by tensors of two odd-degree homology classes.
When \(t=3\bmod4\), the base degree is also \(3\bmod4\) and
the sign is positive. Filter higher torsion coefficients by
powers of three. By the low sphere groups \cite[Table~1]{IWX},
only the three middle terms of the next table survive this test.
Put \(S_m=k[u,v]_m\), with the subscript denoting polynomial degree.
Arrows are dual to the homological differentials.
\[
 \begin{array}{cc|c|ccccc|c}
 t&j_0&\text{factor}&\multicolumn{5}{c|}{\text{dual sequence}}
          &\text{ranks}\\ \hline
 10&16&xy&S_5&\xrightarrow{P^1}&S_7&\xrightarrow{P^2}&S_{11}&6,2\\
 13&13&\ang{x,y}&S_2&\xrightarrow{P^2}&S_6&\xrightarrow{P^1}&S_8&3,4\\
 20&6&1&S_1&\xrightarrow{P^1}&S_3&\xrightarrow{P^2}&S_7&2,2
 \end{array}
\]
Tensor each row with the indicated factor. Since
\(V|_P=2+3(\R[P]\ominus\R)\), \(P^1\) of the virtual Thom
class is zero and so is \(P^2\). The antipodes give \(-P^1,P^2\)
in the dual calculation. The ranks, before the common factor,
follow by sending \(u^a v^b\) under \(P^j\) to the sum of
\(u^{a+2i}v^{b+2(j-i)}\) with coefficients
\(\binom ai\binom b{j-i}\). Both orders of the adjacent composite
are zero and each middle term is exact.

We give the operation and page checks for this computation.
The operations involving stems \(10,13,20,23\) are
\eqref{eq:ops}. For the sphere interval \([3,10]\), the Postnikov
invariant that attaches stem ten restricts trivially to stem seven. A nonzero
degree-four operation there would be a unit times \(P^1\), detected
by \(C_\alpha\), contrary to \(\alpha\pi_7\widehat{\Sp}=0\).
It consequently factors through the projection to stem three.
If this invariant were zero, the tenth stem would split off.
This is incompatible with Lemma~\ref{lem:adem}, since \(h\)
has source with cells six and ten, and the projection of
\(\alpha h\) to the tenth-stem layer is nonzero. More explicitly,
the top quotient remains injective on this element because
\(\alpha\pi_7\widehat{\Sp}=0\), whereas a composite through
\(S^3\) into \(\Sigma^{10}Hk\) is zero. The factor is therefore
a unit times \(P^2\). Mapping this interval to the fiber of
\(\Sigma^3P^2\), with isomorphisms on the end stems, reads
the required \(d_8\).

To justify the table at the indicated pages, first use the
connective cover starting at the coefficient stem of a source
and project to the required upper truncation. Map back to the
sphere by naturality. The three outgoing targets are
\((12,13),(5,20),(2,23)\). Possible earlier incoming terms
\((15,11),(11,15),(7,19)\) have positive base sign and disappear.
The \(D\)-coefficient at stem \(23\) is a summand of the sphere
group \cite[Table~A3.4]{Rav}. For the incoming map from stem three
the only intermediate target \((19,7)\) also has positive base
sign. The other incoming sources in the corresponding covers
have no intermediate outgoing differential. Thus the two-dimensional
outgoing kernels in the first and third rows are covered by the
images of the appropriate \(d_8\)'s. In the second row, the
fourteen-dimensional source in the cover \(\tau_{\ge13}D\)
surjects onto the surviving candidates on page eight. The
outgoing kernel on representatives has dimension eight and is
the image of the earlier \(d_4\) from stem ten. Hence all three
rows vanish in the abutment. The filtration is finite in this
total degree by connectivity. This proves the lemma.
\end{proof}

\subsection{The range of the triple product}
Use \(D_{\ge a}=\tau_{\ge a}D\), \(D_{[a,b]}=\tau_{\ge a}\tau_{\le b}D\),
and put
\[
 C=D_{\ge29},\qquad C'=D_{\ge62},\qquad F=D_{\ge95}.
\]
For clarity the needed entries of the comparison fiber are listed
below, with \(b=\beta_1,\ d=\beta_2\). They follow from
\cite[Theorem~7.5.3 and Table~A3.4]{Rav}, removing the image of
\(J\) by \eqref{eq:seg}. Bracketed differential targets and their
sources in that calculation are omitted.
\[
 \begin{array}{c|l}
 t&\pi_tD\\ \hline
 26,29,30& k\{d\},\ k\{\alpha d\},\ k\{b^3\}\\
 27,28,\ 31\text{--}35,\ 56\text{--}61&0\\
 62,65& k\{bd^2\},\ k\{\alpha bd^2\}\\
 63,64,\ 87\text{--}89&0\\
 90,91,92&k,\ k^2,\ k^2\\
 93,94&\Z/9,\ k^2\\
 103&0 .
 \end{array}
\]
In degree \(103\) the two potential classes \(\alpha d\beta_5\)
and \(\alpha b\beta_6\) are differential targets. The sphere
retains an image-of-\(J\) term there. We will use
\begin{equation}\label{eq:highalpha}
 \alpha\beta_6=3x_{93}\ne0,\qquad
 \alpha:\pi_{91}D\xrightarrow{\cong}\pi_{94}D .
\end{equation}
For the second map the generators \(b\gamma_2,bx_{81}\) go to
\(\alpha b\gamma_2,b^2\beta_5\), up to units.

The bottom cell of \(\operatorname{Th}_{BG}V\) is in degree
twenty-six and is negative under \(c\). Through degree twenty-eight
only stem twenty-six of \(D\) can occur on this source. The average
\(f_B\) therefore lifts uniquely to
\[
 g:\operatorname{Th}_{BG}V\longrightarrow C .
\]
Uniqueness follows from the vanishing with suspended source into
\(D_{\le28}\). Lemma~\ref{lem:planezero}, the injection in
\eqref{eq:seg} and the same uniqueness over \(B P\) give
\(g|_{B P}=0\) for every plane. The lift is \(K\)-invariant.

The map \(\widehat{\Sp}\to j\) is a morphism of commutative ring
spectra, since \(j\) is the connective cover of the height-one
local sphere. Forgetting units and pulling back along the zero
algebra gives \(D\) a nonunital commutative algebra structure.
The underlying spectrum is the fiber since the forgetful functor
preserves limits. In particular its triple product has coherent
permutation homotopies.

\begin{lemma}\label{lem:95}
The product \(\mu:C^{\sm3}\to D\) admits a lift
\(m:C^{\sm3}\to F\).
\end{lemma}
\begin{proof}
The bottom degree of \(C^{\sm2}\) is \(58\), and \(D_{[56,61]}=0\).
The double product lifts uniquely to \(C'\). To see that
\(C'\sm C\to D_{\le94}\) vanishes, extend the indicated bottom
classes over the Moore spectrum to obtain
\[
 \Sigma^{62}M\longrightarrow C',\qquad
 \Sigma^{29}M\vee\Sigma^{30}M\longrightarrow C ,
\]
using \(bd^2\) in the first map and \(\alpha d,b^3\) in the second.
Each is an isomorphism from its bottom degree through two degrees
higher and is onto in the next degree. Here \(\pi_1M=\pi_2M=0\)
and \(\alpha bd^2\) generates degree \(65\). The cofiber of the
smash of the two maps starts in degree \(62+29+4=95\).
Precomposition is therefore injective with target \(D_{\le94}\).

Write tildes for extensions across Moore cofibers, with the
indicated shifts understood. The extension of \(bd^2\) is unique
since \(\pi_{63}D=0\). In the first product take \(d^2\widetilde b\)
and \(d\widetilde\alpha\). In the sphere the product has a factor
\(d^3\widetilde b\in[\Sigma^{88}M,\widehat{\Sp}]=0\), since
sphere stems \(88,89\) vanish. In the second take
\(bd\widetilde d\) and \(b^2\widetilde b\). The product has a
factor \(b^3d=0\) \cite[Theorem~A(2)]{Davies}. In each expression
one factor may first be taken in \(D\), and the degree then
lifts it to the stated cover. The shifted Moore smash sources
are suspension spectra of finite spaces. Thus the injection in
\eqref{eq:seg} for the trivial group proves both vanishings in
\(D\). The cofiber argument and the fiber sequence defining \(F\)
now give the lift.
\end{proof}

\subsection{Choosing the lift under permutations}
Write \(W_0=C^{\sm3}\). We claim that \(m\) in Lemma~\ref{lem:95}
can be chosen so that for each \(\sigma\in\mathfrak S_3\) the
difference \(m\sigma-m\) factors as
\begin{equation}\label{eq:perm}
 W_0\longrightarrow\Omega D_{[93,94]}\longrightarrow F .
\end{equation}
We prove the claim by considering the components of nullhomotopies
of \(\mu\) in \(D_{\le94}\). They form a torsor under
\([\Sigma W_0,D_{\le94}]\). The coherent symmetry of \(\mu\)
acts on this torsor by precomposition and concatenation with the
specified comparison path. The coherence homotopies give the
group law on components. After projection to \(D_{\le92}\)
the set of realizable components is a torsor under
\[
 B_{\mathrm{im}}=\im\big([\Sigma W_0,D_{\le94}]
                    \longrightarrow[\Sigma W_0,D_{\le92}]\big).
\]
Since \(\Sigma W_0\) begins in degree \(88\) and \(D_{[87,89]}=0\),
the latter target can be computed using \(D_{[90,92]}\).
Stable mod-three operations of degrees two and three vanish,
so this interval splits. Its three coordinates are
\[
 u_0\in H^{89}(W_0;k),\qquad
 v_0\in H^{90}(W_0;k^2),\qquad w_0\in H^{91}(W_0;k^2).
\]

For the extension to stem \(93\) put
\(\iota_9:k\to\Z/9,\ 1\mapsto3\).
The coefficient sequence gives
\[
 0\to kP^1\xrightarrow{\iota_{9*}}[Hk,\Sigma^4H\Z/9]
   \longrightarrow kP^1\xrightarrow{\beta} \mathcal A^5 ,
\]
where \(\mathcal A^5\) denotes the stable operations in degree
five. Since \(\beta P^1\ne0\), the invariant from stem \(90\)
is a multiple of \(\iota_9 P^1\). It is nonzero by
\(\alpha\beta_6=3x_{93}\) in \eqref{eq:highalpha}, as a zero
invariant would lift the generator through \(\Sigma^{90}Hk\)
and annihilate the action of \(\alpha\). The other two coordinates
have operations of degrees two and three into \(H\Z/9\), both
zero by the coefficient sequence. Thus liftability imposes
\(\iota_{9*}P^1u_0=0\). Since \(\ker\iota_{9*}=\im\beta\), this
implies \(\beta P^1u_0=0\).

To see that \(u_0=0\), note that
\(C_{\le35}\simeq\Sigma^{29}Hk\vee\Sigma^{30}Hk\).
With bottom generators \(x,y\), bases in degrees \(29\) through
\(33\) are
\[
 x,\quad(\beta x,y),\quad\beta y,\quad\varnothing,\quad P^1x .
\]
Each basis tensor of degree \(89\) has an \(x\) in some position.
Project its \(\beta P^1\)-image onto \(\beta P^1 x\) in that
position, retaining the other two entries. That coefficient
detects precisely the input tensor up to sign, since
\(\beta P^1x,P^1\beta x,P^1y\) are independent in degree
\(34\). These projections prove injectivity. They make no use
of a splitting above degree \(35\).

After \(u_0=0\) the class lifts to the cover starting in degree
\(91\). The degree-two and degree-three mixed operations between
\(H\Z/9\) and \(Hk\) vanish by the coefficient sequence. The only
possible invariant into stem \(94\) is a matrix times \(P^1\)
from stem \(91\), and it is invertible by \eqref{eq:highalpha}.
A nonzero kernel vector would lift through \(\Sigma^{91}Hk\).
Thus \(P^1v_0=0\). Every factor of a tensor in degree \(90\)
has degree at most \(31\), and \(P^1\) is injective on the
displayed bases in these degrees with images in degrees \(33\)
through \(35\). Projecting onto the position of the high-degree
factor proves \(v_0=0\). The ranks of the two tests with one copy
of \(k\) are \(15,20\).

Every third coordinate lifts since only degree-two and degree-three
operations intervene above stem \(92\). We have therefore proved
\[
 B_{\mathrm{im}}=H^{91}(W_0;k^2),\qquad
 H^1(\mathfrak S_3;B_{\mathrm{im}})=0 .
\]
For the second equality, the signed tensor basis has stabilizers
of order at most two because \(91\) is not divisible by three.
Apply Shapiro's lemma orbit by orbit. Choosing a projected
nullhomotopy as origin gives a displacement one-cocycle. Its being a coboundary allows a new origin fixed by the group. Choose
an actual preimage among the nullhomotopies in \(D_{\le94}\).
All permutation differences then come from
\([\Sigma W_0,D_{[93,94]}]\). The connecting map into \(F\)
gives \eqref{eq:perm}.

\subsection{The symmetry needed on a line}
For \(G=L\oplus E\), let
\[
 T=F_{\mathrm{Sp}}(S^V,C)^{hL},\qquad
 T'=F_{\mathrm{Sp}}(S^{3V},F)^{hL}
\]
be mapping spectra with remaining naive \(E\)-action. Using the
same \(EL\) coordinate in three factors and then \(m\) gives
\(\nu:T^{\sm3}\to T'\). We need only
\begin{equation}\label{eq:nu}
 \nu_*:\pi_7(T^{\sm3})^+\longrightarrow\pi_7 T'
 \quad\text{invariant under permutation of the inputs}.
\end{equation}
Permuting the three \(V\)-blocks is joined to the identity by
complex linear equivariant isometries since \(V\) is a sum of
realified complex characters. The residual difference in
\eqref{eq:perm}, on the indicated positive part, factors through
\[
 [\Sigma^8\operatorname{Th}_{BL}(3V|_L),D_{[93,94]}]^+ .
\]
Its bottom degree is \(86\). Inversion is positive on degrees
seven and eight of \(BL\), also for the order-nine coefficient
by its coefficient sequence, and the Thom orientation is negative.
This group vanishes, proving \eqref{eq:nu} without dividing by six.

\subsection{One relative cube on the full singular set}
Put \(X=S(V)\), \(X_L=S(V^L)\),
\(A_0=\bigcup_L X_L\) and \(B=\coprod_P S(V^P)\).
In each circle select the orbit of the unit normalization of
\(\one_P-\tfrac13\one_G\), and denote their union by \(B_0\).
Both sets are \(K\)-invariant. Put \(Y=X/B_0,\ Z=X/B\) and let
\(q:Y\to Z\). With \(B_L=X_L\cap B,\ B_{0L}=X_L\cap B_0\), we have
\[
 B/B_0=\bigvee_P(G/P)_+\sm S^1,\qquad
 A_0/B=\bigvee_L Z_L,\quad
 Z_L=X_L/B_L,\qquad Y_L=X_L/B_{0L}.
\]
Each \(X_L\) contains exactly the four circles indexed by the
planes through \(L\). These quotients retain all \(52\) incidences.

In the mapping cone of \(B/B_0\to Y\), nullhomotope the reduced
diagonals on the attached cone to obtain
\[
 d_j:Z\to Y^{\sm j},\qquad d_jq\simeq\Delta_Y^{(j)}
 \quad (j=2,3).
\]
Use nullhomotopies within \((B/B_0)^{\sm j}\), working on each
circle within its own smash power. This is possible because
\(B/B_0\) is a suspension. For \(j=3\) two choices differ by a
map out of \(\Sigma(B/B_0)\). On the orbit of \(P\) the target
of fixed points is a wedge of \(3\)-spheres with zero \(\pi_2\).
Thus \(d_3\) is invariant under permutations up to homotopy,
and one may obtain it by first applying \(d_2\) and then the
diagonal on either factor, in any order of the three outputs.
The construction restricts to \(Z_L\to Y_L^{\sm3}\) for each \(L\).

The vanishing of \(g|_{B P}\) for all \(P\) gives a single
relative lift \(r_0:(S^V\sm Y)_{hG}\to C\) of the pullback of
\(g\) over \(X\). The triple relative product formed with \(d_3\)
is independent of the three choices of lift. Indeed each
difference is a connecting image \(\partial v\). For a second
relative class \(t\), writing \(j_X:X_+\to Y\) and
\(i_0:(B_0)_+\to X_+\), the relative diagonal and the module
formula give
\[
 (\partial v)\smile t=(\partial v)\smile j_X^*t
       =\partial(v\smile i_0^*j_X^*t)=0 .
\]
For the first equality use \(Y\to Y\sm X_+\) followed by
\(1\sm j_X\). Combine this pair first in the factorization of
\(d_3\) to get the desired vanishing on \(Z\).
The argument already holds with smash products of coefficients.
It also applies on taking homotopy orbits with a common \(EG\)
coordinate, and with an additional common base.

Postcompose the relative cube by \(m\). This gives a class
\begin{equation}\label{eq:cube}
 z\in[(S^{3V}\sm Z)_{hG},F] .
\end{equation}
After forgetting the relative condition and mapping to the
sphere it agrees with the restriction of the cube of the
completed sphere image of \(f_B\) over \(X\). We next show
that this same \(z\) vanishes on each \(Z_L\).

\subsection{A simultaneous relative lift over a finite base}
Fix \(L\) and \(G=L\oplus E\) as above. Choose \(EG=EL\times EE\).
The group \(L\) fixes \(X_L\) pointwise. By adjunction the
restricted relative factor and triple product lie in
\([Y_L,T]^{hE}\) and \([Z_L,T']^{hE}\), where these brackets
denote derived maps of naive \(E\)-spectra. The common diagonal
on \(EL\) gives precisely \(\nu\). The absolute factor comes
from \(s\in[S^0,T]^{hE}\), and \(s|_J=0\) for every one of
the four lines \(J=P/L\) by the vanishing of \(g|_{B P}\).

Take \(K_7=(EE)^{(7)}\) in the bar construction, a finite free
\(6\)-connected \(E\)-space with inversion. The projection
\[
 p_7:(K_7)_+\sm Z_L\longrightarrow Z_L
\]
has a stable \(E\)-section \(\ell\). In fact the free open part
of \(Z_L\) has dimension seven and admits an \(E\)-map to \(K_7\)
by extending over free cells. Its graph gives a map on one-point
compactifications because \(K_7\) is compact. Average the stable
section under \(c\), so \(\ell^*p_7^*=1\). We use this section
only on a completed product of three factors.

Over \(D_0=K_7/E\) take the relative product using the common
\(K_7\) coordinate, that is, use the triple diagonal of \(K_7\)
together with \(d_3\). Equivalently use sections of the associated
bundles of spectra. The maps \(K_7/E\to BE,\ K_7/J\to BJ\)
are isomorphisms on cohomology in degrees one and two with
constant coefficients. For degree-zero maps from suspension
spectra we may first use \(T_{\ge0}\).

Choose the complex character \(\lambda\) of \(L\) so that
\[
 V=V^L\oplus(\lambda\otimes\C[E])_{\R},\qquad
 V^L=\R[E]\ominus\R .
\]
The action of \(E\) on the first block lifts to
\(\operatorname{Spin}(8)\), by odd order, and its action on the
complex multiplicity space of the second block lands in
\(\operatorname{SU}(9)\), by the evenness of the permutations.
Both classifying spaces are \(3\)-connected. Thus the representation
bundle is \(L\)-equivariantly trivial on the three-skeleton,
by trivializing the two multiplicity bundles. The same holds for
the precomposition action defining \(T\).
If a spectrum \(N'\) has only two consecutive homotopy groups,
then \([\Sigma^iN',N']=0\) for \(i>1\). Hence
\(B\operatorname{Aut}(N')\) is \(2\)-truncated, and this
trivialization on the three-skeleton suffices to trivialize the
families \(T_{[0,1]},T_{[2,3]}\) over the full base.
Normalize at the standard vertex fixed by \(c\), using the given
\(c\)-action on that fiber, and average the stable equivalence
under \(c\). Its value at the vertex is still the identity,
so it is still an equivalence.

On each \(K_7/J\) we also need the full family. Write
\(\delta_{\R}=\rho_J-2\) for the reduced real character plane
of \(J\). As in Section~\ref{sec:geometry},
\(\delta_{\R}^2=-3\delta_{\R}\) and its filtration is at least
four. Thus \(3\delta_{\R}=0\) on the seven-dimensional base.
Its complexification gives \(3(\xi_J+\xi_J^{-1}-2)=0\)
for the faithful complex line \(\xi_J\).
These are exactly the two reduced multiplicity bundle classes,
since \(V^L|_J=2+3\rho_J\) and \(\C[E]|_J=3\C[J]\).
Stable triviality on each \(L\)-isotypical block trivializes the
family of mapping spectra \(T\) there.

For the following use of constant two-stage spectra, recall that
the fiber of \(\Sp\to HR\) starts in degree three. Smashing with
\(HR\) consequently preserves the lowest two stems and their
truncation. In \(HR\)-modules two consecutive stems split since
\(R\) has global dimension one. We can retain the \(c\)-action by
averaging a splitting normalized on homotopy groups.

The image of \(s\) over \(D_0\) in \(T_{[0,1]}\) vanishes, since
its constant degree-zero and degree-one coordinates are detected
on the four \(K_7/J\)'s. Choose a lift to \(N=T_{\ge2}\) over
the whole \(D_0\). It still vanishes over every \(K_7/J\).
Indeed after trivialization the maps from
\(\Sigma(K_7/J)_+\) to \(T_{[0,1]}\) use only the constant
\(\pi_1 T\) and all lift to \(T_{\ge0}\). Hence passing from
\(N\) to \(T_{\ge0}\) is injective on degree-zero classes there.
Since \(K_7\times_E B_{0L}=\coprod_J K_7/J\), this single
lift pulls back over \(K_7\times_E X_L\) with a simultaneous
relative lift over the indicated subspace. We may average each
choice under \(c\). Independence of the relative cube shows
that computing with these factors and then mapping to \(T\)
recovers \(p_7^*(z|_{Z_L})\) after \(\nu\).

\subsection{Returning from seven dimensions to the genuine class}
Keep the triple product valued in \(N^{\sm3}\) until after
pullback by \(\ell\). Put \(N_0=T_{[2,3]}\) and let \(p:N\to N_0\).
The fiber of \(p^{\sm3}\) begins in degree \(4+2+2=8\).
On the seven-dimensional free based complex \(Z_L\) this gives
an isomorphism on the mapping groups in use. The dimension
bound before pullback is fourteen, so the inverse comparison
is used only after the section.

Write \(A_i=\pi_i T\). In the constant family
\[
 N_0\simeq\Sigma^2 HA_2\vee\Sigma^3 HA_3,\qquad
 HR\sm N_0^{\sm3}\simeq (HR\sm N_0)^{\sm_{HR}3}.
\]
The bottom two stems of the product are thus calculated by
derived tensor product over \(R\). Replacing one factor by a
fiber above degree three affects only degrees at least eight.

The absolute degree-two coordinate over \(D_0\) belongs to
\(H^2(D_0;A_2)\) and vanishes on all four lines. For a basis
\(x,y\) of \(H^1(BE;k)\) it equals \(a\,xy\) for some
\(a\in A_2[3]^+\). Indeed in the universal coefficient sequence
the term \(\Ext^1_R(E,A_2)\) is detected on two basis lines.
The other term \(\Hom_R(\Lambda^2 E,A_2)\) is represented by
coefficient maps \(k\to A_2\) on \(xy\), which restricts to
zero on every line. Inversion fixes \(xy\).
Pull back \(xy\) to \(K_7\times_E X_L\) and choose an invariant
relative lift \(\eta\) mod three along \(K_7\times_E B_{0L}\).
By independence of choices in the projected coefficients we may
use \(a\eta+\gamma\) for the relative factor in \(N_0\), with
\(\gamma\) its degree-three coordinate. This requires no lift
of the newly chosen \(\eta\) to \(N\).

Let \(U_L=(X_L\setminus B_L)/E\). Its free cover is a \(7\)-sphere
minus four circles and is \(4\)-connected. Inversion preserves
the orientation of \(V^L\), so
\[
 H_c^6(U_L;k)\cong H_1(BE;k)\ \text{ is negative},\qquad
 H_c^7(U_L;R)=R\ \text{ is positive}.
\]
For the term with three degree-two inputs first use universal
coefficients \((\Sigma^2 Hk)^{\sm3}\). Its sixth stem is \(k\),
so its invariant degree-six coordinate vanishes after the section.
Compute the next stem with three copies of the resolution
\(R\xrightarrow{3}R\). In homological degree one the differential
is three times the sum, and the image from degree two is spanned
by \(3(e_j-e_i)\). In the integral kernel basis
\(e_0-e_2,e_1-e_2\) the columns are \((-3,3),(-3,0),(0,-3)\).
Consequently
\begin{equation}\label{eq:tor}
 J_1=\pi_7((\Sigma^2 Hk)^{\sm3})
     =\ker(k^3\xrightarrow{\sum}k),\qquad
 J_1^{\mathfrak S_3}=k(1,1,1),\quad (J_1)_{\mathfrak S_3}=0.
\end{equation}
The shifts by two are even. Thus permutations act on the three
coordinates, and each difference generator is negated by a
transposition. This proves the assertion about coinvariants
even though the invariant line is nonzero.

For any naive \(E\)-spectrum \(Q\) there is a natural map
\begin{equation}\label{eq:top}
 H_c^7(U_L;\pi_7Q)\cong[Z_L,\tau_{\ge7}Q]^{hE}
     \longrightarrow [Z_L,Q]^{hE}.
\end{equation}
The first group allows local coefficients. For \(Q\) starting
in degree six its image is the kernel of the sixth projection.
In our case the coefficient actions on homotopy groups are
trivial, since each element of \(E\) is connected to the identity
within the \(L\)-isotypical blocks of \(V\). We can take positive
preimages under \eqref{eq:top} by averaging. With \(i_N:N\to T\),
the actual map on coefficients is
\[
 \pi_7(N_0^{\sm3})^+
 \xrightarrow{(p^{\sm3}_*)^{-1}}\pi_7(N^{\sm3})^+
 \xrightarrow{(i_N^{\sm3})_*}\pi_7(T^{\sm3})^+
 \xrightarrow{\nu_*}\pi_7T'.
\]
The first two arrows commute with permutations and the last
is invariant by \eqref{eq:nu}. Thus, after applying the three
copies of the coefficient map \(1\mapsto a\), the composite
kills \(J_1\) by \eqref{eq:tor}. By naturality of \eqref{eq:top}
the cubic term with three degree-two inputs maps to zero.

For two degree-two inputs and one degree-three input, the three
placements start in degree seven, have equal images by the same
symmetry, and are individually killed by three because their
coefficients come from \(a\otimes a\otimes A_3\). Their sum
vanishes. Terms with at least two degree-three inputs start in
degree eight. This proves \(z|_{Z_L}=0\), without requiring
injectivity of the last map in \eqref{eq:top} or multiplicativity
of the section.

\subsection{The free part and the zero section}
All the restrictions just computed are those of \eqref{eq:cube}.
Since \(A_0/B=\bigvee_L Z_L\), exactness gives a lift
\[
 \ol z\in[(S^{3V}\sm X/A_0)_{hG},F] .
\]
We can first average \(z\) under \(K\), since the common kernel
is invariant and its absolute sphere image is fixed, and then
average the lift.

The source models the one-point compactification of the associated
\(3V\)-bundle on \(\mathcal U=(X\setminus A_0)/G\), of total
dimension \(103\). The free cover of \(\mathcal U\) is
\(16\)-connected. For \(95\le s\le103\), Thom isomorphism and
duality give
\[
 \widetilde H^s((S^{3V}\sm X/A_0)_{hG};k)
 \cong H_{103-s}(BG;k)\otimes\ornt(4V).
\]
The orientation character is trivial. The degree-one classes
and their Bocksteins have weights \(1,3,9\bmod26\) over \(\F_{27}\).
There is no monomial of weight zero in positive degrees at most
eight. Replace any triple of identical weights by the next weight
cyclically, preserving the sum modulo \(26\). With at most two
copies of each weight, a positive zero-weight sum must now be
\(26=2(1+3+9)\). The original monomial therefore had at least
six factors, at most three of which could have degree one. Its
degree is at least nine.

The invariant diagonal entries for \(95\) through \(102\) vanish,
also for finite \(3\)-group coefficients by filtering by powers
of three. In degree \(103\) the coefficient group itself vanishes.
Exact averaging and finite convergence give \(\ol z=0\).
On forgetting the relative condition and returning to the
completed genuine sphere by \eqref{eq:seg}, this says that the
cube \(f_S^{\sm3}\) of the completed sphere image of \(f_B\)
restricts trivially to \(S^{3V}\sm X_+\). Smash the cofiber
sequence \(X_+\to S^0\to S^V\) with \(S^{3V}\).
There exists a completed genuine map \(h:S^{4V}\to\widehat{\Sp}_G\)
with \(h(1\sm a_V)=f_S^{\sm3}\), and hence
\[
 h a_{4V}=(f_S a_V)^3=\Theta^3=9\Theta .
\]
It follows that \(9\Theta|_{S(4V)_+}=0\) after completion.
The original \(3\)-local group injects into its completion, so
the same restriction is zero there. Taking a preimage in the
original cofiber sequence produces \(u\in M_4\) with
\(u a_{4V}=9\Theta\). Its geometric fixed-point degree is \(27\).
Together with Appendices~\ref{app:first} and~\ref{app:three}
this proves Proposition~\ref{prop:deg}. \qed

\clearpage
\markboth{AI assistance and references}{AI assistance and references}
\section*{AI assistance}
\phantomsection\addcontentsline{toc}{section}{AI assistance}
OpenAI ChatGPT and Codex generated most of the text and helped
develop the mathematical arguments and check intermediate claims.
Their use also included consulting public sources, writing and
running the finite verification programs and preparing the
\LaTeX{} files.
Rui Hao has checked and understood the overview and the statements
of the main results. The author has not verified all the proofs.
The computational checks were internal. The work has not undergone
external peer review.


\begin{thebibliography}{ABGHR}
\phantomsection\addcontentsline{toc}{section}{References}
\markboth{References}{References}
\raggedright\setlength{\itemsep}{6pt}
\bibitem[ABGHR]{ABGHR}
M.~Ando, A.~J.~Blumberg, D.~Gepner, M.~J.~Hopkins and C.~Rezk,
\emph{Units of ring spectra and Thom spectra},
\href{https://arxiv.org/pdf/0810.4535}{\mbox{arXiv:0810.4535v3}} (2009).

\bibitem[Bal]{Bal}
W.~Balderrama, \emph{Total power operations in spectral sequences},
\href{https://arxiv.org/pdf/2205.07409}{\mbox{arXiv:2205.07409v5}} (2023).

\bibitem[BHZ]{BHZ}
W.~Balderrama, Y.~Hou and S.~Zhang,
\emph{\(C_{p^n}\)-equivariant Mahowald invariants},
\href{https://arxiv.org/pdf/2411.00421}{\mbox{arXiv:2411.00421v3}} (2026).

\bibitem[BR]{Segal}
H.~S.~Bergsaker and J.~Rognes,
\emph{The Segal conjecture for smash powers},
\href{https://arxiv.org/pdf/2207.13408}{\mbox{arXiv:2207.13408v2}} (2023).

\bibitem[Dav]{Davies}
J.~M.~Davies,
\emph{Revisiting the \(\beta_1\)-action on the \(3\)-primary stable
homotopy groups of spheres},
\href{https://arxiv.org/pdf/2511.02324}{\mbox{arXiv:2511.02324v2}} (2026).

\bibitem[Fre]{Freed}
D.~S.~Freed,
\href{https://web.ma.utexas.edu/users/dafr/M392C-2012/Notes/lecture5.pdf}{\emph{More on stabilization}},
Lecture~5 of \emph{Bordism, Old and New}, University of Texas at Austin, 2012.

\bibitem[GQ]{GQ}
J.~P.~C.~Greenlees and J.~D.~Quigley,
\emph{Ranks of \(RO(G)\)-graded stable homotopy groups of spheres
for finite groups \(G\)},
\href{https://arxiv.org/pdf/2205.02382}{\mbox{arXiv:2205.02382v2}} (2022).

\bibitem[Hat]{Hat}
A.~Hatcher, \href{https://pi.math.cornell.edu/~hatcher/AT/AT.pdf}{\emph{Algebraic Topology}},
Cambridge University Press, 2002, corrected electronic text.

\bibitem[IWX]{IWX}
D.~C.~Isaksen, G.~Wang and Z.~Xu, \emph{Stable homotopy groups of spheres},
\href{https://arxiv.org/pdf/2001.04247}{\mbox{arXiv:2001.04247v1}} (2020).

\bibitem[Rav]{Rav}
D.~C.~Ravenel,
\href{https://webhomes.maths.ed.ac.uk/~v1ranick/papers/ravenel2.pdf}{\emph{Complex Cobordism and Stable Homotopy Groups of Spheres}},
second edition, electronic text.

\bibitem[RV]{RV}
H.~Reich and M.~Varisco,
\emph{On the Adams isomorphism for equivariant orthogonal spectra},
\href{https://arxiv.org/pdf/1404.4034}{\mbox{arXiv:1404.4034v3}} (2015).

\bibitem[Sch]{Schwede}
S.~Schwede, \href{https://www.math.uni-bonn.de/people/schwede/equivariant.pdf}{\emph{Lectures on equivariant stable homotopy theory}},
lecture notes, 19 October 2026.
\end{thebibliography}
\end{document}